\documentclass[12pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{tikz-cd}
\usepackage{microtype}
\usepackage[affil-it]{authblk}
\usepackage[
  backend=biber,style=alphabetic,sorting=nyt,maxnames=99,
  giveninits=true,doi=true,url=false,isbn=false,eprint=true
]{biblatex}
\DeclareFieldFormat{eprint:arxiv}{\mbox{\href{https://arxiv.org/abs/#1}{arXiv\addcolon\space\nolinkurl{#1}}}}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdftitle={Strict composition and weak units in dimension four},
            pdfauthor={Zhenyu Sun}}
\ifdefined\pdfinfoomitdate
  \pdftrailerid{}
\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Th}{\Theta_4}
\newcommand{\G}{\mathbb G}
\newcommand{\N}{N_{\Theta}}
\newcommand{\sN}{N_{\mathrm{s}}}
\newcommand{\U}{\mathcal U}
\newcommand{\T}{\mathcal T}
\newcommand{\D}{\mathcal D}
\newcommand{\F}{\mathcal F}
\newcommand{\W}{\mathcal W}
\newcommand{\cB}{\mathcal B}
\newcommand{\Map}{\operatorname{Map}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\pa}{\partial}
\newcommand{\inc}{\hookrightarrow}
\newcommand{\colim}{\operatorname*{colim}}
\newcommand{\hocolim}{\operatorname*{hocolim}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\Sc}{\operatorname{Sc}}
\newcommand{\pr}{\operatorname{pr}}
\newcommand{\m}{\mathbin{\#}}
\newcommand{\Pos}{\Theta^{+}_n}
\newcommand{\Pure}{\Theta^{\mathrm{p}}_n}
\newcommand{\pN}{N^{+}}
\newcommand{\pureN}{N^{\mathrm{p}}}
\newcommand{\Real}{L}

\title{Strict composition and weak units in dimension four}
\author{Zhenyu Sun}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Every complete Segal~$\Theta_4$-space with $0$-truncated four-cell fibres admits a nonunital globular four-category as a representative. Composition is defined on every matching pair of cells of the same dimension and satisfies strict associativity and interchange. Weak units are characterized recursively by their action on realized hom objects. The construction uses a pasting theorem for free three-categories whose two-generators have nonempty input and output paths. Each two-dimensional side of a three-generator must contain a box and have no untouched wire, but its input and output paths may meet at interior vertices. In dimension four we take connected components only after fixing the boundary. We also propose a proof that localization at Dwyer--Kan equivalences gives the $\infty$-category of weak four-categories in this recursive formulation of Simpson's conjecture. In comparing strict labellings, proper two-dimensional factorizations can form essential loops. For connected diagrams with at least two branching boxes, inserting unary generators makes the induced map of subdivision spaces nullhomotopic. We evaluate these generators at weak units.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}
How much of the coherence of a weak four-category can be confined to its units? Simpson proposed a recursive description in which composition is strictly associative and satisfies strict interchange, while units are specified by an existence condition~\cite[Section~7, Conjecture~2]{Sim}. The recursion starts with a set of objects and uses cartesian products of hom objects. In dimension four it gives operations
\begin{equation*}
 a\m_i b \qquad (a,b\text{ of the same dimension }j,\quad 0\le i<j\le 4)
\end{equation*}
whenever the~$i$-target of~$a$ is the~$i$-source of~$b$. We read products in execution order. For any matching rectangle of~$k$-cells we require
\begin{equation}\label{eq:int}
 (a\m_j b)\m_i(c\m_j d)=(a\m_i c)\m_j(b\m_i d)\qquad (0\le i<j<k\le4)\,.
\end{equation}
These operations do not include whiskering by a cell of smaller dimension. For related approaches to weak identity arrows and weak units see Kock~\cite{Kock}, Joyal and Kock~\cite{JK} and Henry~\cite{Henry}. In the semi-strictification of Chanavat and Hadzihasanovic~\cite[Section~4.3 and Theorem~4.43]{CH}, strict composition is defined for round pasting diagrams, and globular operations are obtained with the aid of units. Here the same-dimensional globular operations themselves are part of the strict structure.

Let~$\W_4$ be the $\infty$-category of complete Segal~$\Th$-spaces~$X$ for which the space of four-cells between any prescribed parallel three-cells is $0$-truncated. We impose no invertibility condition on the cells. We first construct strict operations on a representative of each object of~$\W_4$.

\begin{theorem}[Representation]\label{th:rep}
Every $X\in\W_4$ admits a representative~$S$ with sets of cells in degrees zero through four, strict source and target maps and strictly associative compositions satisfying~\eqref{eq:int} on every matching rectangle. The resulting nonunital globular four-category has weak units in the recursive sense of Definition~\ref{def:q}. Its realization by successive unitalization and completion is equivalent to~$X$. The four-dimensional operations compose individual cells with the prescribed three-dimensional boundaries.
\end{theorem}

The second question concerns morphisms. Let~$\U_4$ be the ordinary category of all nonunital globular four-categories satisfying Definition~\ref{def:q}, with strict functors preserving weak units up to equivalence. Write $\mathrm{DK}$ for the Dwyer--Kan equivalences of Definition~\ref{def:q}. We propose the following localization comparison.

\begin{theorem}[Localization comparison]\label{th:pres}
Realization induces an equivalence
\begin{equation*}
             \U_4[\mathrm{DK}^{-1}] \ \simeq\ \W_4
\end{equation*}
of $\infty$-categories.
\end{theorem}

Together with Corollary~\ref{cor:sim}, this comparison addresses the four-dimensional case of Simpson's Conjecture~2 for the recursive interpretation used here. The interpretation matters because an object of a nonunital hom category need not define a strict functor from the terminal category. We define translation by such an object on the realized homs. Proposition~\ref{prop:internal} gives an equivalent test using strict functors in lower dimensions. The objects of~$\U_4$ carry no chosen units, ambient strict category or labelling.

\subsection{The pasting theorem}

The construction of~$S$ begins with a free strict three-category. Draw a two-arrow in a free two-category as a planar diagram whose boxes are generating two-cells. We call it \emph{full} if it has at least one box and every wire from the input to the output meets a box. For example, a horizontal product of two generating two-cells is full even though its input and output paths meet at the joining vertex.

\begin{theorem}[Pasting]\label{th:paste}
Let~$C$ be the strict three-category freely generated by a computad in which every two-generator has nonempty input and output paths and both two-dimensional sides of every three-generator are full. For $1\le j\le3$, the comparison~\eqref{eq:attach} from the nerve of the lower skeleton with the generating~$j$-globes attached along their boundaries to the nerve of the~$j$-skeleton is a monomorphism and a Segal equivalence.
\end{theorem}

In particular, a three-generator can compare a horizontal product with a single two-generator. For regular three-polygraphs the pasting theorem is due to Chanavat~\cite[Corollary~3.38]{Cha}, following Campion~\cite{Cam}. We use their method of subdivisions. A simultaneous substitution lemma for planar diagrams allows us to order the occurrences of three-generators even when the two-dimensional sides have pinches. The fullness assumption applies only to the free category used in the construction. It imposes no restriction on composable pairs in~$S$.

In dimension four the corresponding freeness argument would encounter a separate difficulty~\cite[Comments~2.53 and~3.20]{Cha}. Instead we fix the three-skeleton and take components in each four-cell fibre. Since these fibres are $0$-types, the Segal maps then give strict composition.

\subsection{Two extension problems}
To construct a labelling of the free strict three-category we can use all identity whiskers in the ambient category. Sections~\ref{sec:planar}--\ref{sec:lastdim} solve this extension problem. Sections~\ref{sec:realize} and~\ref{sec:rep} identify the realization of the selected cells with the given weak four-category.

To compare two labellings we have only the same-dimensional operations of the nonunital source. Even in dimension two the space of proper factorizations can contain an essential loop, as Example~\ref{ex:square} shows. We identify the obstruction to extending a path between labellings in Section~\ref{sec:comparison}. In the connected case with at least two branches, inserting unary generators makes the induced map of subdivision spaces nullhomotopic (Lemma~\ref{lem:pad}). Interpreting the new generators as weak units allows us to return to the original labellings without changing the prescribed path on generators (Lemma~\ref{lem:change}). We then compare diagrams of strict functors and pass to their Rezk nerves in Sections~\ref{sec:diagrams} and~\ref{sec:last}.

\subsection{Conventions}
A \emph{computad}, or \emph{polygraph}, is built by freely adjoining generators in each dimension with parallel source and target in the preceding free strict category. We use the convention that a lower cell represents all its iterated identities. Its \emph{dimension} is the least possible degree. A positive computad has generating~$j$-cells with both sides of dimension $j-1$. Our hypotheses imply positivity. In a positive computad the two $(j-1)$-sides of any arrow of dimension~$j$ have dimension $j-1$. This follows by induction on expressions, since counts of generators at top degree add under every lower composition. We allow repeated labels and equal input and output labels.

The globe~$\G_j$ is the free strict category on one~$j$-cell. Its boundary is the union of two copies of $\G_{j-1}$ over their common boundary, with $\pa\G_0$ empty. A theta is a globular sum. Equivalently, a theta of positive dimension is a string of suspensions of lower thetas. In this description it has horizontal columns, within each column a sequence of rows, and in dimension three a string of three-cells in each two-dimensional position. Write $\N C(\theta)=\Hom(\theta,C)$ and $y\theta=\N\theta$. We write~$N$ for the ordinary nerve of a category.

We use the injective simplicial presheaf model localized at the Segal cores, and additionally at completeness when indicated~\cite{Rezk,BSP}. Cofibrations are monomorphisms. Below, nerves of lower-dimensional categories are taken on~$\Th$ as well, by adding identities. For a theta, the Segal core $\Sc(\theta)$ is the union of the nerves of its generating globes. Since every object is cofibrant, simplicial mapping spaces into fibrant targets compute derived maps.

\section{Planar substitution}\label{sec:planar}
A three-dimensional interchange changes the order in which two regions of a planar diagram are replaced. To control longer sequences of interchanges, we first show that pairwise compatible regions can all be replaced at once.
Fix a positive two-computad. A path is an ordered list of edge occurrences. An elementary step replaces a nonempty consecutive sublist by another nonempty list according to a two-generator. A history is a sequence of these steps. Each output edge of a step is a fresh occurrence, even when the label is unchanged. We draw each step as a box with ordered input and output ports. Wires connect output ports to input ports or to the exterior. Write~$H$ for the directed graph on boxes with an edge for each wire connecting two boxes. Reachability is a partial order.

\begin{lemma}\label{lem:plane}
Two histories represent the same two-arrow if and only if a sequence of swaps of adjacent steps on disjoint sublists relates them. The histories of a fixed port diagram are the linear extensions of the order on its boxes. Its labelled port diagram, with the ordered boundary, is rigid.
\end{lemma}
\begin{proof}
Histories modulo these swaps give a strict two-category. Vertical composition concatenates. Horizontal composition performs the steps on the left and then those on the right. Disjoint swaps identify every shuffle with this order, which verifies interchange. Conversely every history can be evaluated in the free strict two-category by using identity whiskers, and the swap is an instance of interchange. The two constructions are inverse on generators and hence on all expressions.

If two consecutive steps are incomparable, the second uses no output of the first. Its input lies entirely on one side of the first step's nonempty output. They can be swapped without changing the port diagram. Adjacent incomparable swaps connect the linear extensions by moving the desired first entry to the front and continuing inductively. Finally the ordered input wires are fixed, so their consumers are fixed with their ordered outputs. Every box is reached in this way since it has a nonempty input. This proves rigidity.
\end{proof}

A context is a two-arrow in which specified fresh generator symbols, called holes, occur once each. An occurrence of a full diagram is exhibited by substitution into a hole. We distinguish occurrences by the boxes they occupy, even when their labels coincide. The following lemma addresses the change in interior vertices when a pinched region is replaced by one box.

\begin{lemma}\label{lem:collapse}
A full occurrence determines its one-hole context uniquely. A finite family of occurrences has a simultaneous context if and only if their box sets are disjoint and the graph obtained from~$H$ by contracting each set to a vertex, discarding its internal edges, is acyclic. Such a context is unique with the holes named.
\end{lemma}
\begin{proof}
Assign the initial path strictly increasing real coordinates at its successive vertices. At each step keep the endpoints of the replaced string and choose fresh interior coordinates strictly between them. Associate to each wire the open interval between its endpoints. This interval has positive length. At a box the intervals of the inputs tile its support, and the outputs tile the same support, up to their endpoints. The assignment is valid in every linear extension, since disjoint steps commute. The coordinates belong to occurrences, so repeated object labels have no effect.

In a witnessing context one can execute all steps of the occurrence consecutively. It is therefore order convex. The exposed input wires of the occurrence are determined by the port diagram since no input wire passes through unused. In the witnessing order they tile one interval. This holds also for the exposed outputs. If the contracted graph is acyclic, choose a topological order of it and expand each contracted vertex by an internal history. The result is a linear extension of~$H$. Just before a block is performed all its exposed inputs are present. They must be consecutive, since their intervals tile one interval and all intervening wires would have positive length. Thus that block can be replaced by its single hole, with precisely the prescribed input and output words. The ordered port graph of this contraction is forced. This proves sufficiency and uniqueness. A simultaneous context supplies the required acyclic graph by taking its own history.
\end{proof}

\begin{lemma}[Simultaneous substitution]\label{lem:flag}
If each pair in a finite family of full occurrences admits a simultaneous context, then the family admits one.
\end{lemma}
\begin{proof}
Use the coordinates of Lemma~\ref{lem:collapse}. Take the given blocks and all remaining boxes as singleton blocks. At any coordinate~$t$ away from the finitely many endpoints the boxes whose supports contain~$t$ form a chain. Indeed there is just one wire across~$t$ on the current path, and each step changing it supplies the wire for the next such step. A block meets this chain exactly when its supporting interval contains~$t$, by fullness. Its intersection is consecutive by convexity.

Orient the intersection graph of the open intervals of the blocks by the order on such a chain in the overlap. The orientation is well defined. Opposite orders at two positions would give paths in both directions between the blocks, which precludes pairwise contraction. For a pair involving a singleton this also follows from convexity. Every triangle has a common interior position and is transitively oriented. Every undirected cycle of length at least four has a chord, as is seen by taking the interval of smallest right endpoint on the cycle. A shortest directed cycle could have no chord, so the oriented graph is acyclic. Every wire between distinct blocks gives an oriented edge of this graph by taking~$t$ in that wire. Apply Lemma~\ref{lem:collapse}.
\end{proof}

\section{The order of three-dimensional replacements}
Let~$C$ satisfy the hypotheses of Theorem~\ref{th:paste}. We describe a three-arrow by a sequence of local replacements of two-arrows. The main point is that one can identify the occurrences of three-generators independently of the sequence.

A \emph{state} is a two-arrow. A step applies a three-generator in a specified one-hole context. Two steps in distinct holes of a common context can be performed in either order, giving a \emph{square}. At a given state, an incoming occurrence specifies the output side of its generator and an outgoing occurrence specifies the input side. Two such occurrences are compatible if they admit a simultaneous context.

\begin{lemma}\label{lem:square}
Three-arrows of~$C$ are paths of steps modulo square swaps. A swap at a specified adjacent pair, if possible, determines the opposite pair uniquely. Any three incident, pairwise compatible occurrences at one state determine a single cube with those three square corners.
\end{lemma}
\begin{proof}
For the path description, take the indicated quotient and use concatenation for $\m_2$. To compose paths in a two-context, vary one slot at a time and place the current two-states in the remaining slots. Two successive changes of different slots commute by a square, and a square inside one slot is still a square in the whole context by substitution. Thus the result depends only on the classes of the paths. Substitution in stages gives the same path class by taking the same order of individual changes. This gives the strict laws at levels zero and one, including their interchange. Interchange with level two follows by interleaving. An unchanged two-state is a constant context entry. Evaluation in any strict three-category respecting the generators is consequently well defined and forced, giving the free category.

At the intermediate state of two steps a swap requires a common context for the incoming and outgoing occurrences. Their actual boxes are specified by the two steps and rigidity. Lemma~\ref{lem:collapse} gives uniqueness. For three signed occurrences use Lemma~\ref{lem:flag}, then substitute either side in each slot. Uniqueness gives the prescribed square corners.
\end{proof}

\begin{theorem}[Order of occurrences]\label{th:trace}
Each three-arrow~$a$ has a finite poset $E(a)$ of occurrences whose linear extensions are in bijection with its sequential histories. Adjacent occurrences can be exchanged exactly when they are incomparable. If $\dim a=3$, factorizations of~$a$ under $\m_2$ into nonidentity factors correspond bijectively to chains of nonempty proper order ideals of $E(a)$. The empty chain gives the one-factor decomposition. For an identity on a lower cell, $E(a)$ is empty.
\end{theorem}
\begin{proof}
Mark the steps of one history by distinct names and transport the names across square swaps. Transpositions in nonadjacent positions commute and a transposition is its own inverse. For the braid relation consider the executable route
\begin{equation*}
 ABC\ \longrightarrow\ BAC\ \longrightarrow\ BCA\
 \longrightarrow\ CBA \,.
\end{equation*}
At the state following~$B$ in the middle two histories, the three occurrences $B^-,A^+,C^+$ are pairwise compatible by the three swaps. Here the superscripts signify incoming and outgoing steps. Lemma~\ref{lem:square} gives the whole cube. Thus the other braid route is executable, with the identical marked endpoint. The same argument in reverse gives the converse. By the word property of the symmetric group~\cite[Theorem~3.3.1]{BB}, any word for a permutation can be brought to any reduced word for it by braid moves, distant commutations and deletions of adjacent equal transpositions. Hence any reduced route to an attainable permutation works, and the resulting marked history is unique.

Order the names by precedence in every attainable permutation. To realize an arbitrary linear extension, start at a current attainable order and choose an adjacent inversion relative to the desired extension. The inverted names are incomparable, so some attainable order reverses that pair. A reduced route from the current order to that order can start by exchanging the pair, since the exchange lowers the inversion distance by one. The preceding argument applies starting at the current marked history. Thus the exchange is executable. Repetition gives the desired extension.

Two different markings cannot give the same unmarked history. At the first difference after a common prefix both possible next names are minimal in the remaining poset. They can be placed next to one another in either order immediately after this prefix. With a given prefix, changes of the suffix leave the prefix steps fixed, since linear extensions of the remainder are connected by adjacent swaps. The two possible next steps must therefore be the outgoing steps of the same square. These have disjoint nonempty supports, so they are distinct. This contradicts equality of the two unmarked histories. The marking is therefore intrinsic up to unique renaming.

Finally a cut is specified by its ideal of executed events. Orders inside successive differences of ideals are connected by internal swaps, so they give the same factors. Conversely, histories chosen for a list of factors give the same ideals independently of those choices, since changes inside factors are swaps there. This proves the factorization assertion.
\end{proof}

\begin{lemma}\label{lem:product}
For $i=0,1$ and $a=b\m_i c$, the event order of~$a$ is the disjoint union of the orders of the factors. A factor of dimension below three contributes the empty order. The identifications by occurrences are compatible with iterated substitution.
\end{lemma}
\begin{proof}
Start with a shuffle of histories in the two slots. All shuffles are possible by interchange. A swap between different slots is the context square and does not change the histories in either slot. For a swap within a single slot the common context in the large state restricts to a common context in that slot. Indeed the two marked box sets are disjoint there, and any cycle in the contracted graph of the smaller state would be a cycle in the larger contracted graph. Both horizontal and vertical composition preserve the internal wires of the slot. Lemma~\ref{lem:collapse} gives the local context, and its expansion in the large state is the given one by uniqueness. Induction on swaps now shows that every history has the shuffle form. Tracking named occurrences in nested contexts gives the same assignments independently of the order of substitution.
\end{proof}

When $E(a)$ is an antichain, the whole history can be recovered from a single planar diagram. We shall use this observation to reduce one case of the subdivision problem to dimension two.

\begin{lemma}\label{lem:anti}
Under $\m_0$ and $\m_1$, the three-arrows with discrete event order, including identities on two-arrows, are the two-arrows of a free positive two-category. It has the original objects and edges, the old two-generators and, for each three-generator~$z$, one new two-generator $\bar z$ with the same exterior one-boundaries as~$z$.
\end{lemma}
\begin{proof}
An arrow with discrete event order admits every permutation of its steps. At the initial state each occurrence can be first, and all such first occurrences are pairwise compatible by the square swapping the two chosen first steps. The first step with a fixed name is independent of the remaining order. Lemma~\ref{lem:flag} gives one common context. For any ordering, the step at a later position in the resulting cube is the given one. Indeed a history with that next event can be reached by bringing the event past the preceding events from the front. Induction on the prefix length and uniqueness of the squares give the assertion. Equivalently, after performing one step the other outgoing occurrences are determined by its pairwise squares, and the same argument applies to the suffix.

Replace the holes of this unique context by the symbols $\bar z$, retaining stationary boxes. Conversely expand each marked symbol to its step and each other box to an identity. Lemma~\ref{lem:product} gives discrete order and ensures closure under the two products. The two constructions are inverse by uniqueness of the simultaneous context. They respect composition by substitution.
\end{proof}

\section{Subdivisions of a free arrow}\label{sec:sub}
A subdivision of~$a$ records a shape and the label of each piece. To include the trivial subdivision, let $\D^+(a)$ have as objects the functors $u:\theta\to C$ that preserve the dimensions of generators and send the total composite of $\theta$ to~$a$. We call the image of the total composite the \emph{principal arrow} of~$u$. A morphism from~$u$ to $v:\eta\to C$ is a functor $p:\theta\to\eta$ with $vp=u$ that takes the total composite to the total composite. Such a functor is \emph{active}.

We use a skeleton of the category of thetas. The globe selecting~$a$ is initial in $\D^+(a)$. Deleting it gives the category $\D(a)$ of proper subdivisions. Positivity implies that a dimension-preserving labelling of the generators preserves the dimension of every composite. Thus each presentation of~$a$ has dimension $\dim a$.

\subsection{Separating the top-dimensional cuts}
For a nonempty finite poset~$E$ write $\F(E)$ for chains of proper nonempty ideals, ordered by inclusion and including the empty chain. Put $\F^*(E)=\F(E)\setminus\{\varnothing\}$. If~$E$ contains a comparable pair, the nerve of $\F^*(E)$ is contractible. Indeed this nerve subdivides the nerve of the proper nonempty ideal poset. Choose a minimal~$e$ with a strict successor. The maps
\begin{equation*}
 I\ \subseteq\ I\cup\{e\}\ \supseteq\ \{e\}
\end{equation*}
contract that poset, since $E\setminus\{e\}$ is not an ideal.

Following the subdivision method of~\cite[Section~2]{Cha}, we separate cuts in the top direction from all lower cuts. For an arrow~$a$ of dimension $j=2,3$, collapse every string of~$j$-globes in a presentation to its single composite. Call the resulting presentation a base presentation. It combines its slots at levels at most $j-2$, allowing slots below dimension~$j$. Let $\cB^+(a)$ be the full category of these presentations and $\cB(a)$ its punctured version. In dimension two use the order on boxes of Lemma~\ref{lem:plane} for~$E$, with factorization by vertical cuts. In dimension three use Theorem~\ref{th:trace}.

\begin{samepage}
\begin{lemma}\label{lem:groth}
Restrict ordered partitions to the events of each finer slot and discard empty parts. With these transition maps there is an isomorphism
\begin{equation*}
 \D^+(a)\ \cong\
 \int_{b\in\cB^+(a)}\ \prod_{\text{$j$-slots }u\text{ of }b}\F(E(u))\,.
\end{equation*}

\end{lemma}
\end{samepage}
\begin{proof}
A theta of dimension two is a string of columns with a possibly empty list of boxes in each. A theta of dimension three replaces each two-position by a possibly empty string of three-cells. Thus the omitted data over a base consist precisely of the top factorizations of its~$j$-slots. A list of nonidentity factors is a chain of cuts by Lemma~\ref{lem:plane} or Theorem~\ref{th:trace}.

To identify morphisms, recall that in wreath notation a map of thetas consists of a map of outer ordinals and, for each source interval, one lower map to each column in its image interval. An active map has outer endpoints fixed and the lower maps on these columns active. Iterating this description allocates the finer slots to the old slots. At the level just below the top, a lower slot without a top string may map to other such slots only, since the whole target string has to be covered. In each allocated top string the map of ordinals preserves endpoints and may repeat positions, which represents an identity on that slot during an old layer. Replacing every nonempty top string by one interval therefore gives a base map.

For $j=2$ the event order of a juxtaposition is the disjoint union of the orders of the columns. For $j=3$ apply Lemma~\ref{lem:product}. Thus each old cut prescribes exactly the number of refined factors completed in each slot, provided the restricted cut occurs among the finer cuts. These numbers determine the ordinal maps uniquely. Conversely when all these cuts occur, the ordinal maps so obtained reconstruct the old factors by interchange, including the constant slots. This proves the description on arrows. Nested restrictions agree by the occurrence identifications in Lemma~\ref{lem:product} and their planar counterparts.
\end{proof}

\begin{lemma}\label{lem:join}
The nerve of $\D(a)$ has the homotopy type of the join of the nerves of $\F^*(E(a))$ and $\cB(a)$, with the join with the empty category interpreted as the other factor.
\end{lemma}
\begin{proof}
Delete the global initial pair in Lemma~\ref{lem:groth}. This replaces the fibre over the initial base by its punctured fibre. There are no maps from a noninitial base to the initial one, since active dimension-preserving maps can only refine a globular sum. All other fibres have initial objects. Replacing each of them by a point gives an objectwise weak equivalence of diagrams of categories. The homotopy colimit theorem for Grothendieck constructions~\cite{Thomason} gives a weak equivalence on the total nerves. The initial base has a unique arrow to every other base. Thus the new total category has exactly one arrow from each object of $\F^*(E(a))$ to each object of $\cB(a)$, and none in reverse. This is the categorical join.
\end{proof}

\begin{proposition}\label{prop:sub}
If~$a$ is a nongenerating arrow of positive dimension in~$C$, then the ordinary nerve $N\D(a)$ is contractible.
\end{proposition}
\begin{proof}
For a path of length at least two the subdivision into edges is terminal. For $j=2,3$ a comparable pair in $E(a)$ suffices by Lemma~\ref{lem:join}. If the box order is discrete in dimension two, the diagram is a horizontal list of single boxes and unused wires. Its base presentations are subdivisions of the path of these symbols. There is a unique maximal horizontal subdivision. It is nontrivial unless the arrow is one generator.

In dimension three with discrete event order use Lemma~\ref{lem:anti}. Write $\bar a$ for the resulting two-arrow. The category $\cB^+(a)$ is $\D^+(\bar a)$ in that free two-category. Indeed every slot inherits discrete event order by Lemma~\ref{lem:product}. Flatten each three-slot to a two-slot in the new alphabet. In reverse, raise each two-slot containing a new symbol to a three-slot, with the two sides obtained by expanding the input and output states. A two-slot with no new symbol is unchanged. These assignments also identify the refinement maps. In each marked old slot the top map is the whole expansion on the marked subslots, with identities on the rest, hence is forced. The two procedures are inverse. If $\bar a$ is one generator then~$a$ is one three-generator. Otherwise the punctured base has contractible nerve by the dimension two case. Lemma~\ref{lem:join} finishes the proof.
\end{proof}

\section{Attaching composites along their proper parts}\label{sec:nerve}
A generator may occur several times in a composite. We therefore attach all presentations of the same arrow together, retaining their maps to~$C$ throughout. Put $C_{<j}$ for the strict truncation retaining arrows of degrees less than~$j$, with identities above. We use the map
\begin{equation}\label{eq:attach}
 B_j(C)=\N C_{<j}\amalg_{\coprod_{x}\N\pa\G_j}
             \coprod_x\N\G_j \ \longrightarrow\ \N C_{\le j}\,,
\end{equation}
where~$x$ runs over generating~$j$-cells. The two sides in the lower nerve are their actual composite boundaries. The pushout is homotopy invariant, since the leg into the globes is monic.

By an \emph{embedded subpasting} we mean an inert inclusion of a globular sum. Recursively, it selects a consecutive interval of columns and a subpasting in each selected column. Not every monomorphism is inert. For instance, the long edge $[1]\to[2]$ is active and monic, but it skips the middle vertex.

\begin{lemma}\label{lem:proper}
Let $J_\theta\subseteq y\theta$ consist of the sections whose least supporting subpasting is proper. If $\theta$ is not a globe, $J_\theta\inc y\theta$ is a Segal equivalence.
\end{lemma}
\begin{proof}
Use the poset of all proper embedded globular sums in $\theta$. The homotopy colimit of their representables is objectwise equivalent to $J_\theta$. For a fixed section the indexing poset of its factorizations has a least element, its principal image. Here we use active factorization for globular sums, equivalently the consecutive intervals of the wreath description in Section~\ref{sec:sub}, as in~\cite[Proposition~2.30]{Cha}. Replace each term by its Segal core. The core inclusions are natural for inert maps and are termwise Segal equivalences. Each section in the resulting union has a least supporting generating globe, since a subpasting of a globe is a globe. This globe is proper. Thus the homotopy colimit of the cores gives $\Sc(\theta)$ up to objectwise equivalence. Its map to $y\theta$ is a Segal equivalence.
\end{proof}

\begin{lemma}\label{lem:collapseTheta}
A map $\theta\to C$ factors as a collapse followed by a dimension-preserving presentation of its principal arrow. The factorization is unique up to unique isomorphism. If a map factors through a dimension-preserving presentation, the map to its source has exactly the same collapse.
\end{lemma}
\begin{proof}
A generator sent below its degree has every higher coface sent below its degree by positivity. Take a maximal such generator, set it equal to an identity and identify its two immediate sides. On a globular sum this deletes one maximal globe, replacing it by the common side. In wreath notation it is the elementary degeneracy at that position. Repeat until dimensions are preserved. The quotient has precisely the relations setting the lowered generators equal to identities on their sides, with the consequent identifications of boundaries. This description by its universal property gives uniqueness. Every collapse is a split epimorphism. The final assertion follows because a dimension-preserving presentation preserves dimensions of all composite cells.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:paste}]
Give an arrow~$a$ the lexicographic weight
\begin{equation*}
 \bigl(n_3(a),n_2(s_2a),n_1(s_1a)\bigr)\,,
\end{equation*}
where $n_i$ counts occurrences of generators of degree~$i$ in an arrow of degree at most~$i$, and $s_i$ is the~$i$-source, equal to the arrow below that level. Restriction of a dimension-preserving presentation to a proper subpasting strictly lowers this weight. Indeed, the first coordinate sums the positive counts of the individual three-globe labels. If it stays constant, no three-globe is omitted. Each retained row then has its original two-source. The second coordinate sums the positive two-generator counts of these sources, including those of rows with empty top string. Equality of the first two coordinates therefore forces every row to be retained. Each retained column now has its original one-source, so omitting a column strictly lowers the last coordinate. Retaining every column, row and top position gives the whole theta. This argument also covers the lower-dimensional cases.

A generator has only its globe as a dimension-preserving presentation. Indeed a nonglobular presentation splits across some level~$k$ into two factors of dimension greater than~$k$. The generator count in the top degree would force a single occurrence of the given generator, and a nontrivial lower whisker would increase a lower source count. By Lemma~\ref{lem:collapseTheta}, the sections with that generator as principal arrow are exactly the collapses onto its globe followed by its classifying map, with distinct collapses giving distinct sections. This proves monicity in~\eqref{eq:attach}, even when the two attaching sides have the same image.

For each nongenerating~$j$-arrow~$a$ use the following pair of ordinary colimits over $\D^+(a)$, with $\theta_u$ denoting the domain of~$u$.
\begin{equation*}
 L_a=\colim_u J_{\theta_u}\ \longrightarrow\
 M_a=\colim_u y\theta_u \,.
\end{equation*}
An active map between these presentations preserves dimensions and sends proper subpastings to proper subpastings by the weight inequality. The transition maps also preserve the complementary sections, since they are active. The two parts thus remain disjoint in the colimit and $L_a\to M_a$ is monic. The complement at a test object $\xi$ is the set of maps $\xi\to C$ with principal arrow~$a$. Indeed such a map factors through its nondegenerate presentation, which is initial among its active factorizations by Lemma~\ref{lem:collapseTheta}. In particular this description includes collapsed sections.

The square
\begin{equation*}
\begin{tikzcd}[column sep=large]
 \displaystyle\hocolim_{u\in\D(a)}J_{\theta_u}\arrow[r]\arrow[d]&
 \displaystyle\hocolim_{u\in\D(a)}y\theta_u\arrow[d]\\
 L_a\arrow[r,hook]& M_a
\end{tikzcd}
\end{equation*}
is a homotopy pushout. Evaluate at $\xi$ and work over each element of the lower right set. Over a proper section the two upper fibres coincide and the lower left fibre is a point. Over a complementary section the upper right fibre is the nerve of its active factorizations through the punctured category. It has the initial factorization just described unless the nondegenerate presentation is the globe. In that case the fibre is $N\D(a)$, since the whole globe is selected uniquely in each presentation. This is contractible by Proposition~\ref{prop:sub}. The upper left and lower left fibres are empty in this second calculation. This proves the assertion. Lemma~\ref{lem:proper} now makes $L_a\inc M_a$ a trivial Segal cofibration.

Starting at $B_j(C)$, adjoin the nongenerating~$j$-arrows in order of weight. Each stage is an ordinary pushout of the coproduct of $L_a\inc M_a$ at that weight. Proper sections are already present, and the description of the complement proves the pushout objectwise. The lexicographic order is well founded, and at limit stages we take unions. The resulting transfinite composite is a trivial cofibration.
\end{proof}

\begin{remark}\label{rem:functorial}
These attachments can be made functorial for maps sending generators to generators. For such a map, decompositions of an image lift uniquely to decompositions of the given arrow by~\cite[Lemma~2.2.8]{Henry}. Apply that lemma recursively to a fixed expression for each theta, also to its refinements. Thus the labelled presentation categories with their domain functors are identified. Equivalently use the terminal positive polygraph~\cite[Section~2.2]{Henry}, retaining the generator shapes allowed here. Fullness depends only on the shape. There is a set of possible pairs $L_a\inc M_a$, indexed by the resulting arrow shapes. Chosen fillers against those pairs suffice to extend a labelling in~\eqref{eq:attach} naturally under generator-preserving maps.
\end{remark}

\section{Four-cells with fixed boundary}\label{sec:lastdim}
In the last dimension we fix the entire three-dimensional boundary before taking connected components. This makes the four-dimensional operations strict and avoids a freeness assumption on four-dimensional pastings.

Let $i:\Theta_3\inc\Th$ be the inclusion and let $r:\Th\to\Theta_3$ collapse every string of four-cells to an identity. Every map to a theta of dimension at most three factors uniquely through this collapse. Thus $r\dashv i$ and left Kan extension along $i^{\op}$ is given by $i_!F=F\circ r^{\op}$. In particular $i_!$ preserves monomorphisms and objectwise weak equivalences, so $i^*$ preserves injective fibrancy.

Fix a strict three-category~$B$ and a labelling $\lambda:\N B\to X$ in an injectively fibrant complete Segal~$\Th$-space. Since $\N B=i_!N_{\Theta_3}B$, this amounts to a labelling on~$\Theta_3$. Write $i_*$ for right Kan extension along $i^{\op}$. By adjunction, $(i_*Y)(\theta)$ is the mapping space from the~$\Theta_3$-nerve of the three-skeleton of $\theta$ to~$Y$.

\begin{lemma}\label{lem:H}
The simplicial presheaf
\begin{equation*}
 H_\lambda=X\times_{i_*i^*X}i_*(N_{\Theta_3} B)
\end{equation*}
is Segal. If~$X$ has $0$-truncated four-cell fibres, then $H_\lambda$ is objectwise $0$-truncated and
\begin{equation*}
 \N D_\lambda\ \xleftarrow{\ \sim\ }\ H_\lambda\longrightarrow X
\end{equation*}
is natural, where $D_\lambda$ is a strict four-category with three-skeleton~$B$. For parallel three-cells $u,v$ in~$B$ its set of four-cells from~$u$ to~$v$ is
\begin{equation*}
                  \pi_0 X_4(\lambda u,\lambda v)\,.
\end{equation*}
Here $X_j(s,t)$ denotes the fibre of restriction to the specified globe boundary.
\end{lemma}
\begin{proof}
Write $B_\theta$ for the three-skeleton of $\theta$. It is freely generated by the globular generators of $\theta$ of degree at most three. Their union is $i^*\Sc(\theta)$, since the restriction of a four-globe consists of its two three-dimensional faces glued along their common boundary. The inclusion of this union into $N_{\Theta_3}B_\theta$ is a Segal equivalence. Indeed, apply~\eqref{eq:attach} successively in dimensions one through three, using the same proof on~$\Theta_3$. All the attaching boundaries here are globular.

The restriction $i^*X$ is Segal, since $i_!$ carries the lower representables and their cores to the corresponding presheaves on~$\Th$. Consequently $(i_*i^*X)(\theta)$ is equivalent to the space of compatible labels on $i^*\Sc(\theta)$. This is the Segal limit for $i_*i^*X$. Moreover, the map $X(\theta)\to(i_*i^*X)(\theta)$ is induced by the inclusion $\N B_\theta\inc y\theta$, so it is a Kan fibration. The other object over $i_*i^*X$ is the discrete nerve of the strict extension of~$B$ with one four-cell between each parallel pair of three-cells. The displayed pullback therefore computes a homotopy pullback of Segal objects and is itself Segal.

Below degree four the pullback is the discrete nerve of~$B$. At the four-globe it is the disjoint union over actual parallel pairs of the stated fibres. The Segal condition gives $0$-truncation on every theta. Applying $\pi_0$ now yields a strict Segal presheaf of sets since the limits in question are limits of $0$-types. Such a presheaf is the nerve of a strict four-category by~\cite[Proposition~11.22]{Rezk}. This gives $D_\lambda$ and the displayed maps.
\end{proof}

In particular, the two possible associations of three four-cells and the two products in~\eqref{eq:int} agree as \emph{elements} in the same output set. It is essential to take the fibre first. A path in the total space may move the three-dimensional boundary and hence identify cells whose boundaries must remain distinct.

\section{Weak units and realization}\label{sec:realize}
A \emph{nonunital globular~$n$-category} consists of a set of objects, a nonunital $(n-1)$-category $A(x,y)$ for each ordered pair, and strictly associative composition functors
\begin{equation*}
 A(x,y)\times A(y,z)\longrightarrow A(x,z)\,.
\end{equation*}
In dimension zero we use sets. All functors in this recursive definition are strict. Equivalently, we have globular cells with same-dimensional compositions satisfying associativity and interchange. Thus any collection of cells in a strict category that is closed under faces and same-dimensional products gives such an object.

Write $\sN A$ for its rectangular semisimplicial nerve. In outer degree~$p$ it is the disjoint union, over strings $x_0,\ldots,x_p$, of the products of the inner nerves of the $A(x_{a-1},x_a)$. In degree zero this gives the object set, constant in the inner directions. If~$A$ is obtained by selecting cells in a strict category, its nerve maps to the ambient nerve restricted to rectangular grids and injective ordinal maps.

\begin{definition}\label{def:q}
In dimension zero let~$\U_0$ be the category of sets, with bijections as equivalences and discrete spaces as realizations. For $n>0$ require the hom objects of~$A$ to belong to $\U_{n-1}$ and the composition functors to be morphisms in $\U_{n-1}$. Write $|A(x,y)|$ for the recursive realization of a hom object.

A \emph{weak unit} at~$x$ is a one-cell $e:x\to x$ such that $e\m_0 e$ is equivalent to~$e$ in $|A(x,x)|$ and, for each~$y$, both translations
\begin{equation*}
\begin{aligned}
 e\m_0(-)&: |A(x,y)|\longrightarrow |A(x,y)|,\\
 (-)\m_0 e&: |A(y,x)|\longrightarrow |A(y,x)|
\end{aligned}
\end{equation*}
are equivalences. These translations use the realized composition functors.

We put~$A$ in~$\U_n$ if it satisfies the inner requirements above and admits a weak unit at every object. A morphism is a strict functor that preserves weak units up to equivalence at every level. No choice of units is part of the data. A morphism $F:A\to B$ is a \emph{Dwyer--Kan equivalence} if it is essentially surjective on objects and
\begin{equation*}
 |A(x,y)|\longrightarrow |B(Fx,Fy)|
\end{equation*}
is an equivalence for every pair $x,y$. Essential surjectivity is tested in the ordinary category with hom sets the equivalence classes of objects of the realized homs.
\end{definition}

To complete the recursive definition, realize the hom objects and form the resulting nonunital category object with discrete object set. The square of either translation by~$e$ is equivalent to translation by $e\m_0 e$, and hence to the original translation. An invertible idempotent in a homotopy category is the identity. Thus both translations are homotopic to the identity. In particular, the weak units give the identity classes in the ordinary category just used.

Since the object set is discrete, these units together give a quasi-unit in the sense of~\cite[Definition~4.7]{Hau}. Any two weak units at~$x$ are equivalent, as their product is equivalent to each of them. By~\cite[Theorem~4.14]{Hau}, unitalization inverts restriction from unital category objects to quasi-unital ones with quasi-unital maps. We define $|A|$ by unitalizing and then completing. Completion preserves the hom objects up to equivalence and is essentially surjective. Both operations preserve finite products and disjoint unions, as detailed below. We pass between complete iterated Segal spaces and complete~$\Theta_n$-spaces by the rectangular comparison of~\cite[Corollaries~7.2 and~7.3]{BR}.

\subsection{Positive maps and rectangular restriction}

For localization we need a functor on ordinary categories of models. We construct it by extending the nerve to all thetas and forcing the weak units to become equivalences.

Let $\Theta^+_0=*$ and write $i:\Pos\inc\Theta_n$ for the subcategory with all objects and only \emph{positive} maps. A map is positive if its outer ordinal map is injective and every inner map from a source column to a traversed target column is positive. Write $\Pure$ for the full subcategory of $\Pos$ on the \emph{pure} thetas, those whose maximal generators have a common dimension. The rectangular functor $\rho:\Delta_{\mathrm{inj}}^n\to\Pure\inc\Pos$ repeats the inner rectangle in each outer column. Here $\Delta_{\mathrm{inj}}$ consists of finite nonempty ordinals and order-preserving injections.

For a nonunital category~$A$ the positive nerve $\pN A$ assigns to $[k](\theta_1,\ldots,\theta_k)$ the set
\begin{equation*}
 \coprod_{x_0,\ldots,x_k}\,\prod_{a=1}^k
                 \pN(A(x_{a-1},x_a))(\theta_a)\,.
\end{equation*}
Every traversed string is nonempty, so positive maps act by restriction and composition. Let $\pureN A$ denote the restriction to $\Pure$. Then $\rho^*\pN A=\sN A$. On either positive site the Segal condition means that the value on a theta is the homotopy limit of the values on its generating globes, with their boundary identifications.

\begin{lemma}\label{lem:rectdense}
A Segal presheaf of spaces on $\Pos$ or $\Pure$ is the derived right Kan extension of its rectangular restriction.
\end{lemma}
\begin{proof}
For $\theta=[k](\theta_1,\ldots,\theta_k)$ put $I_\theta=(\rho\downarrow\theta)$. We prove the assertion and contractibility of $I_\theta$ together by induction, starting with the point. Retain just those rectangles whose outer map has image a consecutive interval. This inclusion is final. Indeed a rectangle with outer map $b:[r]\to[k]$ and inner parameter $t\in\Delta_{\mathrm{inj}}^{n-1}$ factors canonically through the whole interval $[b(0),b(r)]$ with parameter~$t$, keeping its individual inner maps. Any factorization through an interval receives a unique map from this one, using the inclusion of intervals and the given change of parameter. Thus the opposite limit is unchanged.

On the interval category the diagram of values is right Kan extended contravariantly from the intervals of length zero and one. For each vertex or edge of an interval with parameter~$t$, every smaller rectangle landing on that vertex or edge factors uniquely through its restriction at~$t$. The required limit is therefore the outer Segal limit. The same calculation applies to constant diagrams, since the spine is contractible.

It remains to take the limit over vertices and edges. The indexing category before passage to the opposite is the Grothendieck construction of a contravariant diagram on the incidence category of the spine (arrows from vertices to edges). Its fibres are $\Delta_{\mathrm{inj}}^{n-1}$ at vertices and $I_{\theta_a}$ at edges. The functor associated with an incidence forgets the inner map. All fibres are contractible by induction and the contraction of $\Delta_{\mathrm{inj}}$ obtained by adjoining a last vertex. Since the spine is contractible, the Grothendieck construction has contractible nerve by~\cite{Thomason}. The same interval reduction for constant diagrams now proves that $I_\theta$ is contractible.

The vertex diagrams are constant. Restricting one along an incident edge projection preserves its limit by this contractibility. Consequently a cone is a family of cones on the edges agreeing at their endpoints. The edge limits are the values on $[1](\theta_a)$ by induction applied to the presheaf on suspensions. Their Segal limit is the value on $\theta$, as required.
\end{proof}

\subsection{Extension and markings}

\begin{lemma}\label{lem:markedKan}
Ordinary left Kan extension $i_!$ of simplicial presheaves preserves
monomorphisms and computes derived left Kan extension.
\end{lemma}
\begin{proof}
Every map $f:\theta\to i\xi$ factors uniquely as a reduced map~$u$ followed by a positive map, by the following recursive rule. We work with skeletal thetas. For each source column separately factor the inner maps to the successive traversed columns by induction. Replace each maximal consecutive run of identical reduced inner maps by one copy with its own target. The resulting columns, concatenated over the source, form the target of~$u$. Empty strings stay empty. The residual positive map expands each run and uses the inner positive factors. In dimension zero use the identity.

Positive postcomposition replaces each run entry by a nonempty string of copies with unchanged reduced part, by induction. Hence~$u$ is invariant. The outer endpoints of the residual are fixed by~$f$ at the original column boundaries and by the changes of reduced part within each column. Its inner maps are forced inductively. Applying this to~$u$ itself gives identity residual. Thus $(\theta\downarrow i)$ has an initial object in each component, and
\begin{equation*}
 (i_!Y)(\theta)=\coprod_{u:\theta\to\kappa\ {\mathrm{reduced}}}Y(\kappa)\,.
\end{equation*}
The opposite of each component has a terminal object. The formula thus computes the homotopy colimit as well as the colimit, and it preserves monomorphisms.
\end{proof}

For a simplicial presheaf~$Y$ on~$\Theta_n$ with marked vertices at globes, we construct $\Lambda Y$ as follows. Let $c_d:y\G_d\to y\G_{d-1}$ be the collapse of the top cell, for $1\le d\le n$. Form its simplicial mapping cylinder
\begin{equation*}
 C_d=(y\G_d\times\Delta^1)\amalg_{y\G_d\times\{1\}}y\G_{d-1}\,.
\end{equation*}
For every marked~$d$-cell attach a copy of $C_d$ along its end at $0$. Take a functorial fibrant replacement of the result in the complete Segal model. This construction is functorial for maps preserving marked vertices.

The attachments compute a homotopy pushout because the cylinder inclusions are monomorphisms. For a fibrant complete target~$X$, restriction from $C_d$ to the end at $0$ models the degeneracy
\begin{equation*}
 X(\G_{d-1})\longrightarrow X(\G_d)\,.
\end{equation*}
By~\cite[Corollary~11.17]{Rezk} this map is an equivalence onto the union of components of equivalences. Its homotopy fibre at a marked image is therefore contractible if the image is an equivalence and empty otherwise. Mapping out of $\Lambda Y$ selects precisely the components of maps that carry every marking to an equivalence.

\begin{proposition}\label{prop:realize}
For $A\in\U_n$ put $\Real A=\Lambda(i_!\pN A)$, marking the images of all weak units in every dimension. This strict functor represents the recursive realization. Its unit $\ell_A:\pN A\to i^*\Real A$ is a natural labelling. For every fibrant complete Segal~$\Theta_n$-space~$X$ there are natural equivalences
\begin{equation*}
 \Map(\Real A,X)\simeq
 \Map_{\mathrm{mark}}(\pN A,i^*X)\simeq
 \Map_{\mathrm{mark}}(\sN A,\rho^*i^*X)\,.
\end{equation*}
Here mapping spaces are derived and the subscript selects the components carrying marked cells to equivalences. One can also compute the middle term on $\Pure$. The functor~$\Real$ preserves and reflects Dwyer--Kan equivalences in the sense that $\Real F$ is an equivalence exactly when~$F$ is a Dwyer--Kan equivalence. In dimension four~$\Real$ takes values in~$\W_4$.
\end{proposition}
\begin{proof}
The first equivalence follows from the mapping cylinder construction, adjunction and Lemma~\ref{lem:markedKan}. The second follows from Lemma~\ref{lem:rectdense} applied to the target, on either positive site. Markings are detected on rectangles because every globe is rectangular.

We identify the last mapping space by induction on~$n$. For $n=0$ it is the space of maps from a discrete set. For $n>0$ work with complete iterated Segal spaces. In outer degree~$p$ realize
\begin{equation*}
 A_p=\coprod_{x_0,\ldots,x_p}\,\prod_{a=1}^p A(x_{a-1},x_a)
\end{equation*}
in $\mathcal V=\mathrm{Cat}_{(\infty,n-1)}$. The functors between these levels preserve the inner weak units by Definition~\ref{def:q}. By induction, realization preserves products and disjoint unions, so the resulting levels form a nonunital category object~$U$ with discrete object set.

First impose the inner marking conditions. For $p>0$ the spine projections detect equivalences in the target at degree~$p$, since its Segal decomposition is a product over a space of objects. At $p=0$ the target is itself a space. Thus at each level the marking condition is precisely the one in the inner universal property. This identification is coherent in~$p$. Indeed the mapping space of diagrams is an end over twisted arrows~\cite[Proposition~5.1]{GHN}. For every arrow of the outer index category, the corresponding map from a source level to a target level preserves the inner markings by naturality. The levelwise universal properties therefore identify the ends.

For the outer markings, pull the target back along the map from the discrete object set of~$U$~\cite[Remark~4.11]{Hau}. In the monoid of equivalence classes of objects of each endomorphism object, the class of the image of a weak unit is idempotent. Such a class is invertible exactly when it is the identity. These comparisons can be made simultaneously because the object set is discrete. This is the quasi-unital morphism condition of~\cite[Definition~4.10]{Hau}, so Theorem~4.14 there identifies the resulting mapping space with maps out of the unitalization.

Finally, $\mathcal V$ is presentable and cartesian closed by the cartesian model of~\cite{Rezk}. As an iterated category of complete Segal spaces it is an absolute distributor by~\cite[Definition~7.19]{Rect}. A category object in $\mathcal V$ with object space~$S$ corresponds to a categorical algebra enriched in $\mathcal V$. In degree~$p$ the correspondence identifies a family over $S^{p+1}$ with a functor on that space, and the Segal maps identify its values with products of the hom objects. The correspondence also identifies the two notions of completeness~\cite[Theorems~7.5 and~7.18, Corollary~7.21]{Rect}. We may therefore apply~\cite[Theorem~5.6.2 and Corollary~5.6.3]{GH} to complete the unitalization. Its completion has the required mapping property, and the completion map is fully faithful and essentially surjective.

Products and disjoint unions of these completion maps are again fully faithful and essentially surjective, with complete targets. The same operations on unital objects restrict to the corresponding ones on quasi-unital objects. This proves the preservation assertion used in the induction. The homs between original objects are the recursively realized homs, and every object is equivalent to an original one. Induction on the homs gives the truncation and equivalence criteria.
\end{proof}

In particular, if a strict marked labelling $\alpha:\pN A\to i^*X$ induces an equivalence, mark all equivalence vertices of~$X$. Its adjoint $\alpha^\flat$ gives a natural zigzag
\begin{equation*}
 X\xrightarrow{\eta_X}\Lambda X
           \xleftarrow{\Lambda(\alpha^\flat)}\Real A
\end{equation*}
of equivalences. The two induced labels in $\Lambda X$ agree strictly by naturality of $\eta$.

\section{Recognition and representation}\label{sec:rep}

A labelling of a nonunital nerve can detect both the existence of weak units and the homotopy type of its realization. In the criterion below a coherent labelling is a map of diagrams of spaces. In particular, a span with an objectwise equivalence pointing backwards defines such a labelling.

\begin{lemma}[Recognition by a labelling]\label{lem:recognition}
Let~$S$ be a nonunital globular~$n$-category and~$X$ a complete weak~$n$-category with $0$-truncated top fibres. Suppose a coherent labelling of $\sN S$ in the rectangular restriction of~$X$ is essentially surjective on objects. For each prescribed parallel boundary in~$S$, require surjectivity on components of the corresponding cell fibre in degrees $0<j<n$ and a bijection on components in degree~$n$. For $n=0$ require a bijection $S\to\pi_0X$. Then $S\in\U_n$ and the labelling induces an equivalence $|S|\simeq X$.
\end{lemma}
\begin{proof}
The case $n=0$ follows from the bijection. For the induction step, pull back the outer Segal object of~$X$ to the discrete object set of~$S$ by homotopy pullback. The map on objects is well defined up to coherent homotopy. Indeed in outer degree zero the target is essentially constant in the inner directions, and $\Delta_{\mathrm{inj}}^{n-1}$ has contractible nerve, by adjoining a last vertex in each coordinate. The pulled-back object has the homs of~$X$ between the chosen labels.

For each pair of objects the inner labelling satisfies the induction hypotheses. Hence the hom objects of~$S$ have weak units and their realizations are equivalent to the corresponding homs of~$X$. The same holds for finite products of homs. Composition in~$X$ is a functor and therefore carries tuples of inner units to units. By compatibility with the outer face operators, the image of each such tuple under composition in~$S$ becomes equivalent to a unit under the relevant hom comparison. The hom comparison reflects this condition. Indeed, at each inner level it identifies the realized endomorphism objects and the identity classes. Thus the composition functors of~$S$ preserve inner units.

Proposition~\ref{prop:realize} in dimension $n-1$, applied degreewise and then to the end over the outer index, identifies the resulting nonunital category object with the pullback constructed above. This step uses only the inner universal property.

Lift the identity class at each labelled object to a one-cell of~$S$. Its square is equivalent to it and both translations are equivalences, by the preceding identification. These lifts give weak units. Unitalization by~\cite[Theorem~4.14]{Hau} and completion now give $|S|\simeq X$, since the pullback maps fully faithfully and essentially surjectively to~$X$. The induced comparison is natural in commuting diagrams of labellings, by the mapping property. In particular a strict map compatible with a functor of complete targets preserves weak units, since its target comparison reflects the identity classes.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:rep}]
Take as objects all vertices of $X(\G_0)$. We construct simultaneously a free strict three-category~$B$, a family of selected cells in it and a labelling $\lambda:\N B\to X$. In degrees $j=1,2,3$, for every pair of selected parallel $(j-1)$-cells adjoin a generator for every vertex of the corresponding $X_j(s,t)$. Close the new generators under all same-dimensional products. These are the selected~$j$-cells. At $j=1$ they are nonempty paths, and at $j=2$ they are full by induction on horizontal and vertical products. Inside the ambient strict category there are also identities and mixed whiskerings.

The prescribed lower labelling and the new generating labels define a map from the left side of~\eqref{eq:attach}. Extend it across that map by Theorem~\ref{th:paste} and fibrancy of~$X$. At degree three the fullness just proved verifies the hypothesis on both sides of every new generator. There is no restriction on the parallel pair beyond selection. In particular a single two-generator may be parallel to a horizontal product.

Use $D_\lambda$ of Lemma~\ref{lem:H}. Keep the selected cells through degree three and all four-cells between selected parallel three-cells. These are closed under same-dimensional composition since the lower boundaries of a composite are the indicated boundary composites or the exterior sides. This gives~$S$ with strict associativity and interchange. The rectangular restriction of the zigzag in Lemma~\ref{lem:H}, pulled back along the selected grids, gives the labelling of Lemma~\ref{lem:recognition}. The generating labels cover all components in degrees zero through three. In degree four the fibre formula gives a bijection for every selected boundary. Lemma~\ref{lem:recognition} now applies.
\end{proof}
\section{Comparing two labellings}\label{sec:comparison}
The representation theorem supplies objects of~$\U_4$. To compare morphisms we must work with the operations available in~$\U_4$ itself. In particular, we cannot insert identity whiskers when comparing two given labellings. We shall use the following consequence of full faithfulness of completion on homs. Two objects are equivalent exactly when they are isomorphic in the ordinary category of Definition~\ref{def:q}. Since every object of a realized hom is equivalent to an original one, an equivalence between objects can be represented by an arrow in the given set of cells.

Fix a complete~$X$ representing an object of~$\W_4$ and an injective fibrant replacement of its restriction to $\Theta^{\mathrm{p}}_4$ by a trivial monomorphism into~$Y$. We call $\pureN A\to Y$ a \emph{comparison} if its rectangular restriction satisfies Lemma~\ref{lem:recognition}. The space of~$d$-cells of~$Y$ over any given parallel boundary is a $(4-d)$-type. Indeed the corresponding fibre in~$X$ has this property by downward induction. Completeness in the relevant hom identifies the path space between any two points of the fibre with the equivalences between them, a union of components of the next cell fibre~\cite[Corollary~11.17 and Proposition~11.18]{Rezk}. The induction starts with the four-cell fibres. The assertion passes to~$Y$ by invariance of homotopy fibres.

\subsection{Formal composites}
Let~$P$ be the free nonunital category on a computad of dimension at most three. At each stage generators have arbitrary parallel sides in the preceding free nonunital category. The new operations are terms in the generators at that stage using $\m_i$ on equal-dimensional cells only, modulo associativity and interchange on matching rectangles. This construction leaves all lower-dimensional terms and relations unchanged.

A labelled pure theta determines a cell by its total product. In the free globular case, the positive maps of pure thetas are precisely the assignments of these formal products to generating cells. To see this, split a product into its outer columns. A split within a column at a higher level distributes over consecutive outer columns by interchange, since the common boundary uses the same consecutive string. Iterate on the columns. This is the injective wreath description, and gives the converse and uniqueness as well.

For a term~$p$ of dimension~$d$, let $\D_{\mathrm{p}}^+(p)$ be the category of pure presentations and active refinements with that total term, and let $\D_{\mathrm{p}}(p)$ omit the globe. The number of top occurrences is invariant under the equations. In a nontrivial pure presentation each proper subpasting of the same dimension uses fewer occurrences. There are no degeneracies.

The analogue of Lemma~\ref{lem:proper} holds here. Indeed a positive map into a pure theta has a least supporting subpasting, obtained by taking the traversed outer interval and the recursively obtained supports on its columns. For a source of dimension $d>0$, each inner support is pure of dimension $d-1$ by induction. The resulting subpasting is therefore pure of dimension~$d$. A vertex supports itself, so the argument by cores applies on the pure site.

\begin{lemma}\label{lem:connected}
For a nongenerating term~$p$, the category $\D_{\mathrm{p}}(p)$ has connected nerve. In degree one its nerve is contractible.
\end{lemma}
\begin{proof}
Every nontrivial presentation admits a binary coarsening, by cutting its globular sum in an expression for its total composite. A derivation between any two expressions changes the binary root only by a root associativity or root interchange, since the labels of factors are elements of the free category. For associativity the two cuts refine to the three-term string. For interchange they refine to the matching $2\times2$ grid. These are pure shapes, including when some intervening dimensions have a single position. The claim for degree one follows from the finest string.
\end{proof}

\subsection{The obstruction to extending a path}
Suppose that $f,g:\pureN P\to Y$ are given on all composites and that we have a path between them on the lower skeleton and on the generating~$d$-globes. As in Section~\ref{sec:nerve}, let $L_p\inc M_p$ be the map of ordinary colimits formed from the proper parts and the representables of all pure presentations of~$p$. The same complement calculation attaches $M_p$ along $L_p$.

For this attachment we need a precise closure condition. Call~$u$ a \emph{proper factor} of a~$d$-term~$p$ if it labels the total composite of a proper~$d$-dimensional subpasting in some presentation of~$p$, or if it is obtained by iterating this operation. We include the full lower skeleton throughout. Every proper constituent of a binary expression is obtained in this way by successive binary presentations. The converse can fail. For example, in the two-column presentation of
\begin{equation*}
 (A\m_1 B)\m_0 C
\end{equation*}
with $A,B,C$ distinct two-generators, the first row in the left column together with the right column has label $A\m_0 C$. This term cannot be isolated as a constituent by associativity and interchange alone, since the second row would require an idle right column. Closure under all such subpastings ensures that the map on $L_p$ is already defined when we attach~$p$.

\begin{samepage}
\begin{lemma}\label{lem:ob}
For a composite~$p$ of dimension $1\le d\le3$ write $D=N\D_{\mathrm{p}}(p)$ and suppose the comparison path has been given on $L_p$. Let~$F$ be the space of~$d$-cells over the starting boundary. There is a map from~$D$ to a space~$K$ of paths in~$F$ between two specified endpoints, defined up to homotopy after boundary transport. The path on $L_p$ extends between the given maps on $M_p$ precisely when this map is homotopic to a constant. Whenever extensions exist, their space is contractible.
In dimension three extension is automatic. In dimension two it suffices that every loop in~$D$ have null image in~$K$.
\end{lemma}
\end{samepage}
\begin{proof}
Put $G=y\G_d$ in the pure site and let $\pa G$ be its ordinary boundary. Form
\begin{equation*}
 S_p=L_p\amalg_{\hocolim_{\D_{\mathrm{p}}(p)}J_{\theta_u}}
                  \hocolim_{\D_{\mathrm{p}}(p)}y\theta_u
\end{equation*}
using the simplicial replacement for the homotopy colimits. The map between the homotopy colimits is monic in this model and is a Segal equivalence by the pure version of Lemma~\ref{lem:proper}. Hence $L_p\to S_p$ is a trivial cofibration. There is a homotopy pushout
\begin{equation*}
\begin{tikzcd}[column sep=huge]
 (\pa G)\amalg_{\pa G\times D}(G\times D)
    \arrow[r]\arrow[d]& S_p\arrow[d]\\
 G\arrow[r]&M_p .
\end{tikzcd}
\end{equation*}
The top map uses the principal globe in every presentation. On its boundary the map is independent of the presentation in $L_p$, by the arrows from the initial presentation in the unpunctured category. Evaluating the square at a test object leaves the proper sections unchanged. Each nonglobular active section has contractible factorization nerve since it factors first through itself. On the pure site $G\setminus\pa G$ is supported only on the test globe, at the identity. The active section of the globe has fibre~$D$, an entire summand there, which is replaced by a point. This proves the pushout, including its assertion relative to $L_p$.

The path extends to $S_p$ with a contractible space of choices, by the simplicial lifting axiom with the endpoints fixed. Over the prescribed path on $\pa G$ consider the space~$K$ of lifts on~$G$ with the two given endpoints. Transport over an interval identifies~$K$ up to equivalence with the indicated path space in~$F$. The path on $S_p$ gives a map $D\to K$. By the pushout, extensions form the homotopy fibre of
\begin{equation*}
                   K\longrightarrow \Map(D,K)
\end{equation*}
over the resulting map $D\to K$. This proves the criterion. The construction is natural under restriction to subdiagrams of presentations.

If $d=1$, the displayed map is an equivalence because~$D$ is contractible. For $d=2,3$ the space~$K$ is respectively a $1$-type or a $0$-type. Since~$D$ is nonempty and connected, the constant inclusion is an equivalence onto the union of components of nullhomotopic maps. Indeed evaluation at a vertex retracts the constant inclusion. At a constant map its fibre in that component is the null component of the based mapping space. Its positive homotopy groups vanish, since each positive suspension of the connected space~$D$ is simply connected. In degree two a map to a $1$-type is nullhomotopic exactly when it is trivial on the fundamental group. In degree three every map is constant up to homotopy.
\end{proof}

\begin{remark}\label{rem:substitution}
If a substitution takes a term~$p$ to $p'$ and sends each proper presentation to a proper one, the obstruction on~$p$ for the restricted data is the pullback of the obstruction on $p'$. The same subpasting in the relabelled shape exhibits the image of every proper factor as a proper factor, also after iteration. Relabelling each $\theta$ gives a functor on the indexing categories and a map of the displayed pushouts. In particular it suffices to annihilate the image of the fundamental group, provided comparisons already exist on the proper factors of $p'$. No extension at $p'$ is required.
\end{remark}

\section{Pure two-dimensional factorizations}\label{sec:cuts}
In degree two the obstruction depends on loops in the space of subdivisions. To study those loops, interpret a two-dimensional term in the free unital two-category and use its planar port diagram. Equal pure terms give the same diagram. The converse is not used. A vertical cut is a factorization into two nonempty factors at level one. It determines an ideal of boxes, with a specified pure term on either side. The cuts of a string give nested ideals. In particular two consecutive cuts of a pure string cannot share an unaltered wire. We retain the two factor labels as part of the cut, since we do not assume that the position of a cut determines them.

\begin{lemma}\label{lem:horizontal}
If the port diagram is disconnected, $N\D_{\mathrm{p}}(p)$ is contractible. If it is connected, every presentation of~$p$ is a vertical string. The nontrivial ones are ordered by refinement of strings.
\end{lemma}
\begin{proof}
A separation of the input path into a left and a right nonempty band with no box crossing between them persists on every path through the diagram. Such a separation exists between connected components. Indeed the boxes reached from a contiguous band remain in order until two bands are joined by a box, and no box has empty output. Equivalently the union of the open intervals of the boxes of a connected component in Lemma~\ref{lem:flag} is an interval, and intersecting intervals of boxes give comparable boxes. Fullness covers all the input and output wires.

The term splits uniquely at any such seam. For existence, descend recursively through a horizontal node to the child containing the seam. At a vertical node both children have the seam, and interchange gives the split. For uniqueness this procedure is invariant under the defining equations. In a vertical reassociation the two lists of three projected factors are unchanged. In a horizontal reassociation one restricts the same consecutive list. For interchange the seam is the displayed separation or lies within one column, where the same interchange on the cut portions gives the two answers. This proves invariance also in any larger context.

Repeating gives the maximal horizontal subdivision. In each column of any presentation distribute every internal global seam across all its rows. This gives a refinement, natural under further refinement since every projected row is uniquely determined. The resulting presentation refines the maximal horizontal subdivision. These two comparisons contract the subdivision nerve. Without a seam there is only one column, and an active map of strings is precisely a refinement, its cuts determined by the positive counts of boxes.
\end{proof}

\begin{example}\label{ex:square}
The fundamental group in Lemma~\ref{lem:ob} cannot in general be ignored. Take four successive objects with edges $a_i:0\to1$ for $1\le i\le4$, $b_j:1\to2$ for $1\le j\le2$, $c_k:2\to3$ for $0\le k\le3$, and $\alpha:0\to2$, $\delta:1\to3$. Take the following generators, with $1\le i,k\le3$ in the last two families.
\begin{equation*}
\begin{aligned}
 A&:\alpha\Rightarrow a_1b_1, & J&:b_1\Rightarrow b_2, & D&:b_2c_3\Rightarrow\delta,\\
 C_i&:a_i\Rightarrow a_{i+1}, & B_k&:c_{k-1}\Rightarrow c_k \,.
\end{aligned}
\end{equation*}
Write $\otimes$ for horizontal composition and use juxtaposition for vertical composition. For $i,k\in\{1,2\}$ the four strings
\begin{equation*}
 (A\otimes B_1\cdots B_k)
 (C_1\cdots C_i\otimes J\otimes B_{k+1}\cdots B_3)
 (C_{i+1}\cdots C_3\otimes D)
\end{equation*}
give the same term. Denote the displayed three-row presentation by $T_{ik}$. Combining the first two rows by interchange removes the dependence on~$k$, giving $R_i$. Combining the last two removes the dependence on~$i$, giving $L_k$. No horizontal cut is possible. Every row must act on the strand which passes successively through $A,J,D$, so there are at most three rows. The arrows in this subgraph point to refinements.
\begin{equation*}
\begin{tikzcd}[column sep=2.0em,row sep=1.1em]
 T_{11} & L_1 \arrow[l]\arrow[r] & T_{21}\\
 R_1\arrow[u]\arrow[d] && R_2\arrow[u]\arrow[d]\\
 T_{12} & L_2\arrow[l]\arrow[r]&T_{22}.
\end{tikzcd}
\end{equation*}
The vertices are distinct by the numbers of~$B$ and~$C$ occurrences on the two sides of the cuts. Since the whole nerve has dimension one, this cycle is nonzero in first homology. We shall control the image of this cycle by inserting unary boxes that will represent weak units.
\end{example}

\subsection{Inserting unary boxes}\label{sec:pad}

We will construct a substitution that induces a nullhomotopic map between subdivision spaces. To use this construction inductively, every proper factor of the enlarged term must precede the original term in the induction order.

Call a two-dimensional term modulo associativity and interchange a \emph{word}. By Lemma~\ref{lem:plane} its port diagram is well defined and rigid, so distinct occurrences can carry distinct names even when their labels agree. We retain the types of the wires. A \emph{unary} box has one input and one output. We call the remaining boxes \emph{branches} and order them by reachability.

Order words lexicographically by $(b,p,t)$, where~$b$ counts branches and~$t$ counts all boxes. Set $p=0$ if $b=0$. Otherwise, for each minimal branch $\alpha$ and maximal branch $\beta$ with $\alpha\le\beta$, count the unary boxes on all the input arms from the exterior to $\alpha$ and on all the output arms from $\beta$ to the exterior. Let~$p$ be the minimum of these sums.

Every proper factor in the sense of Section~\ref{sec:comparison} has smaller measure. Indeed a two-dimensional subpasting retains a consecutive interval of columns and a nonempty consecutive range of rows in each retained column. It discards at least one box if it is proper. If all branches survive, every directed path between retained branches survives as well. Such a path stays in one column and its row indices are nondecreasing. Thus the branch order is unchanged, and the exterior arms of its minimal and maximal elements can only become shorter. It follows that~$p$ cannot increase, while~$t$ decreases strictly. The same conclusion follows for iterated restrictions.

For a connected word write $V(w)=\D_{\mathrm{p}}(w)$ for the poset of nontrivial strings ordered by refinement, as in Lemma~\ref{lem:horizontal}.

\begin{samepage}
\begin{lemma}\label{lem:pad}
Suppose~$w$ is connected and has at least two branches. After naming its occurrences separately, one can insert unary generators by a substitution~$q$ such that the induced map $N V(w)\to N V(qw)$ is nullhomotopic and every proper factor of $qw$ has smaller measure than~$w$.
\end{lemma}
\end{samepage}
\begin{proof}
Choose a minimizing pair $\alpha,\beta$. The graph on branches joined along unary strings is connected, so $\alpha<\beta$. Protect the input arms of $\alpha$ and output arms of $\beta$, including all wire segments on them. Set $r=t(w)$. On each unprotected wire between successive old boxes put $2M$ unary boxes, $M$ at each port. On each unprotected exterior wire put $2M$ at its only port. Each inserted box is a fresh unary generator with the same input and output label. It can be evaluated at any endomorphism of the corresponding wire in a target category. We specify~$M$ below. Each side of an old box is padded on all ports or none. Thus this substitution uses only pure products. No protected count changes and other arm counts can only increase.

The diagram of $qw$ is still connected. Thus every immediate proper subpasting lies in a proper vertical factor by Lemma~\ref{lem:horizontal}. If the factor retains all branches, the part cut off at one end is a nonempty unary band on every wire at that end. In particular the factor loses at least one unary box on a protected arm of the minimizing pair. Its second coordinate is then strictly less than $p(w)$. Further restrictions strictly decrease the measure as just proved. This proves the measure assertion, also when a protected arm has length zero, in which case the corresponding cut is impossible.

\smallskip
\noindent\emph{Realizing cuts.}
A cut records an ideal~$I$ of old boxes and a height on each unprotected wire crossing it. The height counts the inserted boxes already used on that wire. The two exterior cuts have heights $0$ and $2M$, respectively. An old proper cut crosses no exterior wire, since each of its two factors acts on every boundary wire. Its height is~$M$ wherever defined.

We describe the factors between cuts, including the compatibility needed when one forgets a cut. For successive cuts with nested ideals, let $h_-$ and $h_+$ denote the earlier and later heights. The number of available inserted boxes on an unprotected wire is
\begin{equation*}
 \begin{cases}
 h_+-h_- & \text{if the wire crosses both cuts},\\
 2M-h_- & \text{if it enters the interval and is consumed there},\\
 h_+ & \text{if it is produced in the interval and leaves it},\\
 2M & \text{if both ends lie inside the interval}.
 \end{cases}
\end{equation*}
We require all these numbers to be at least a common integer~$D$, chosen below.

Where a protected arm meets the interval without its branch, it must be a positive unary band. Where the branch occurs, absorb its remaining protected stacks into it as one operation. The input stacks for $\alpha$ must be either all empty or all nonempty, and likewise the output stacks for $\beta$. This holds at old cuts. Indeed in a parse of the suffix follow $\alpha$ upwards to the first vertical product in whose second factor it lies. If there is none, its inputs already lie on the cut. Otherwise the first factor acts on every incoming wire of $\alpha$, and these actions are unary by minimality. The dual argument uses the prefix at $\beta$.

Set aside any separate protected bands. On the remaining bands, perform the old operations in a linear extension of their order, placing $\alpha$ first and $\beta$ last when present. Give each operation one row. Fill every idle wire of a row with a positive unary string. Split the available inserted strings amongst the rows traversed, including the ports at the ends of the strings. At a branch the incoming strings end and the outgoing strings start independently in port order. No allocation is needed on the protected side of a first or last row. With no operations use one unary row.

The product is independent of the schedule provided each unprotected portion assigned to a row has at least eight letters. For fixed rows, one can move a single intermediate height by one. Detach a unary row on each side of the cut, redistribute the two rows by interchange and associativity, and reattach them. It suffices to detach two letters per wire on each side and transfer one on the chosen wire. The possible heights with these lower bounds are connected by such moves, by moving successively to the componentwise minimum of two allocations.

Two adjacent incomparable operations have disjoint bands. Combine their two rows by interchange into the horizontal product of the two single-operation bands and any remaining unary bands, then split in the other order. For this move choose allocations with sufficient room in both orders, by reserving $32$ letters per row on each unprotected string. On the two affected bands the incoming and outgoing port strings can then each supply an idle part of at least eight letters in the new order. Adjacent swaps connect the orders with the stipulated first and last operations. A wholly unary row can be absorbed into a neighboring row by interchange.

We next check that the scheduled products recover the substituted expressions and compose correctly at intermediate cuts. In the absence of protected arms any pure product of sufficiently padded single operations and unary bands can be put in the preceding form. Induct on its parse. Vertical products concatenate the rows. For a horizontal product, put the rows of the first child before those of the second, drawing the required idle rows from the final port strings of the first child and the initial port strings of the second. This uses only rectangular interchange. A child consisting of unary strings alone can simply be split over the other rows.

For protected inputs, first extract a row containing $\alpha$ with all the available input stacks. At a horizontal node draw an initial idle row from the other child. To see that this is allowed, observe that a subexpression containing $\alpha$ but omitting $\beta$ cannot meet any protected output arm of $\beta$. Otherwise order convexity would put $\beta$ between two boxes of the subexpression. If the subexpression contains both branches, they lie in the same horizontal child because $\alpha<\beta$. In either case the sibling has unprotected input ports.

At a vertical node with $\alpha$ in the first child use associativity. If $\alpha$ is in the second child, the first splits horizontally into the input stacks and the bands on either side. These stacks are separate components there, since no other branch precedes $\alpha$. Extract the first row of the second child by induction. Interchange absorbs the input stacks into $\alpha$ and composes the exterior bands with the idle parts of the extracted row. Split off an initial idle row from these exterior bands and use part of the unprotected output strings of $\alpha$ to place the remaining bands after it. Explicitly, writing $\otimes$ for $\m_0$, after absorption the three bands are
\begin{equation*}
 (L\m_1 u)\otimes(s\m_1\alpha\m_1 v)\otimes(R\m_1 u')\,.
\end{equation*}
Here~$s$ denotes the available protected stacks, omitted if empty. Split the exterior bands as $l_0\m_1 l_1$ and $r_0\m_1 r_1$ with initial unary rows, and write $v=v_0\m_1 v_1$. Interchange gives
\begin{equation*}
 (l_0\otimes(s\m_1\alpha\m_1 v_0)\otimes r_0)
       \m_1(l_1\otimes v_1\otimes r_1)\,.
\end{equation*}
Absent bands are omitted. This proves the extraction without splitting a protected letter. The dual procedure extracts $\beta$ last, and the two extractions are compatible since $\alpha<\beta$. Apply the unprotected procedure to the remainder. This argument applies equally to an old expression and to a concatenation of scheduled intervals, treating an already grouped protected stack as part of its branch. In particular it proves the composition rule even when an intermediate cut falls inside a protected arm.

The length requirement can be fixed before the heights are assigned. There are finitely many old expressions, cuts and flags. The two changes of cuts and the cone described below give only finitely many additional lists, whose order and incidence depend only on the old diagram. For each list consider all admissible orders of its old operations, including both orders in each adjacent swap. Perform the row constructions and concatenations first with strings treated as formal blocks. The number of rows and the required splits depend only on the old operations and these cuts. Let~$m$ bound the depth of successive binary splits of any one block in these finitely many constructions. Choose $D\ge 32\cdot 2^m$ and make each split as evenly as possible. Every resulting portion then has at least $32$ letters. The height moves compare the resulting schedules. Thus each indicated flag gives actual pure factors, and deleting a cut multiplies the two adjacent factors.

\smallskip
\noindent\emph{Contracting the flags.}
Put $M=10(r+2)D$. First, for each old cut~$J$ containing $\beta$, remove $\beta$ and its output arms up to that cut. On the newly exposed input wires of $\beta$ use height $M+(|J|+1)D$, and on other crossing unprotected wires use $M-D$. Leave the other cuts unchanged. The new cut precedes the old one. At a switch from the changed cut to its old version, each unaffected unprotected wire goes from $M-D$ to~$M$. No wire persists across two distinct cuts in an old flag, by purity. Consequently any wire persisting between changed cuts, or from an unchanged earlier cut to a changed one, is an input of $\beta$. The assigned heights have the required order and gaps.

Next, at each cut~$I$ originally lacking $\alpha$, add the remainder of its input arms and $\alpha$. Give its newly exposed output wires height $M-(r+2-|I|)D$ and the other crossing unprotected wires height $M+D$. This advances the cut. At the switch from the old cut to its new version, each unaffected unprotected wire goes from~$M$ to $M+D$. Between two such changed cuts a persistent wire must be an output of $\alpha$. For a later cut already containing $\alpha$, a persistent output of $\alpha$ starts at height at most $M-3D$ and ends at height at least $M-D$. Any other persistent wire must be an input newly exposed at $\beta$, going from at most $M+D$ to at least $M+2D$. Thus the required gaps hold. In these two changes a protected band persisting without its branch can occur only between old cuts or at an exterior interval inherited from an old cut. It then has positive length by purity. The partial stacks at a branch are the ones checked above.

Each change gives a homotopy on flags. Indeed for the first change take an initial segment of changed cuts followed by the old cuts, allowing both versions at the switch. For the second change reverse the roles of the old and new cuts. These are the usual simplices triangulating a prism on the ordered cuts. The scheduling rule supplies their factors compatibly on all faces. Formally one can take the semisimplicial set of lists of $k+1$ proper cuts with their $k+2$ factors, deleting cuts by multiplication. Its subdivision is the nerve of the flag poset since nonempty factors give strictly increasing cuts. In the free simplicial completion of this semisimplicial set, repeated unchanged cuts at a switch are represented by degeneracies.

Every final cut contains $\alpha$ and omits $\beta$. Insert below them the single cut consisting of the protected input arms and $\alpha$ alone, with height $M-(r+4)D$ on every crossing wire. It is proper since it separates $\alpha$ from $\beta$. The least possible height on any final cut is at least $M-(r+2)D$, so the cone cut precedes every final cut with the required reserves. This cones the final map and concludes the proof.
\end{proof}

\begin{lemma}\label{lem:small}
For a connected composite with at most one branch the nerve of the punctured presentation category is contractible.
\end{lemma}
\begin{proof}
With no branch the word is a unary string, and its subdivision into individual boxes is terminal. With one branch every term has a unique description as the input unary bands, then the branch, then the output unary bands, omitting an empty stage. Indeed in a connected diagram the root of any nontrivial expression is vertical. The factor without the branch consists of unary bands, and the factor containing it is still connected since every wire in the diagram meets the branch in one direction or the other. Induction and interchange give the assertion. On either side of the branch the stacks are consequently all positive or all empty. Each cut is before or after the branch. In any string one can insert the cut immediately before the branch if the input stacks are nonempty, and similarly immediately after it on the output side. These insertions are compatible with refinement by the unique description. At least one of the two cuts is available. Inserting all available cuts gives a common refinement of the original string and the fixed string with just those cuts, contracting the nerve.
\end{proof}

\section{Comparisons relative to generating cells}\label{sec:path}
Consider two comparisons $f_A:\pureN A\to Y$ and $f_B:\pureN B\to Y$ in the sense of Section~\ref{sec:comparison}. Let~$P$ be free nonunital through degree $d\le3$ with strict maps $a:P\to A_{\le d}$ and $b:P\to B_{\le d}$. Write $f,g$ for the two induced maps on $\pureN P$, extended by the empty set on higher thetas. Write~$T$ for the union of its lower skeleton and its generating~$d$-globes. A path below means a simplicial homotopy between maps, that is, an edge in the mapping space. One may use paths with several segments, since the mapping spaces and the fibres of restriction along monomorphisms are Kan.

\begin{lemma}\label{lem:change}
Suppose $d=2$. Fix a path~$h$ from~$f$ to~$g$ on~$T$. Replace the image of each generating two-cell on either side by a two-cell equivalent to it in the iterated hom with that fixed boundary. Let $h'$ be any path on~$T$ between these new maps, agreeing with~$h$ in lower degrees. If $h'$ extends over a subpresheaf of $\pureN P$ containing~$T$, then~$h$ extends over the same subpresheaf.
\end{lemma}
\begin{proof}
For a generator~$x$ choose an equivalence three-cell between $a(x)$ and its replacement $a'(x)$. For the corresponding change from $b(x)$ to $b'(x)$ we want to complete the square in the space of two-cells
\begin{equation*}
\begin{tikzcd}[column sep=large]
 f(x)\arrow[r,"h_x"]\arrow[d]&g(x)\arrow[d,dashed]\\
 f'(x)\arrow[r,"h'_x"']&g'(x).
\end{tikzcd}
\end{equation*}
The square must lie over the fixed boundary path, constant vertically. Pull back the fibration of two-cells over that path to the interval. Its trivialization up to homotopy shows that there is a prescribed relative path class on the right making the square commute up to homotopy over the interval. This class is represented by an equivalence three-cell in~$B$. Indeed completeness identifies the path space over fixed boundary with the space of equivalences in the next hom. The comparison from~$B$ is essentially surjective on three-cells at this exact boundary and reflects equivalences. Make the choices for the generators independently.

We now extend these vertical paths to homotopies on \emph{all} words. Let~$s$ replace each two-position of a pure theta of dimension at most two by one three-position, leaving lower thetas fixed. On positive maps use the identity on each new ordinal $[1]$ in the traversed positions. In the wreath description this is a functor. Extend the chosen three-cells by the same two products as in each word. Associativity and interchange make this well defined. Every resulting three-cell is an equivalence because the products induce functors on the corresponding hom categories. Thus on applying the comparison we have a map into the part of $s^*Y$ where each new edge is an equivalence.

Write $E_Y$ for this part of $s^*Y$, and $E_X$ for the analogous diagram of the pure restriction of~$X$. The source and target maps from $E_Y$ to $Y_{\le2}$ are homotopic relative to the lower degrees. Indeed the degeneracy inserting identities gives a common section $X_{\le2}\to E_X$ which is a monomorphism and an objectwise equivalence by completeness on the globes and the Segal condition on the grids. The simplicial lifting axiom gives a homotopy of the two faces into $Y_{\le2}$ constant along this section. On a globe this gives the usual relative class of the path corresponding to an equivalence. The homotopy is normalized on identities, and restriction to the identity section is a trivial fibration of mapping spaces. Now
\begin{equation*}
                 E_X\cup (E_Y)_{\le1}\ \inc\ E_Y
\end{equation*}
is a trivial monomorphism, since $E_X\inc E_Y$ is an equivalence on the specified unions of components. Extend the homotopy by the same axiom with the constant homotopy in lower degrees. Here $Y_{\le2}$ is injectively fibrant because extension of a lower diagram by the empty set preserves trivial monomorphisms. This produces the desired relative homotopies with the specified path classes.

We now concatenate the first change, the extension of $h'$ and the reverse of the second change. On~$T$ the squares identify this path with~$h$ relative to the endpoints, since~$T$ attaches each globe only along its boundary. The restriction of paths with fixed endpoints to~$T$ is a Kan fibration. Lifting the identification gives the claimed extension.
\end{proof}

\begin{theorem}[Relative comparison]\label{th:path}
Let $1\le d\le3$. For each prescribed path between the restrictions of~$f$ and~$g$ to~$T$, the space of paths from~$f$ to~$g$ on $\pureN P$ restricting to that path is contractible. The same holds for the subpresheaf obtained from~$T$ by including all presentations of any family of~$d$-terms closed under proper factors as defined in Section~\ref{sec:comparison}.
\end{theorem}
\begin{proof}
Order the composite words by the number of occurrences in degrees one and three, and by $(b,p,t)$ of Section~\ref{sec:pad} in degree two. Induct simultaneously over all free sources, pairs of strict maps and prescribed generator paths. At each stage restriction of paths with fixed endpoints is a Kan fibration. We compute its strict fibre over the prescribed path. Lemmas~\ref{lem:connected} and~\ref{lem:ob} settle degrees one and three. In degree two Lemmas~\ref{lem:horizontal} and~\ref{lem:small} settle the disconnected diagrams and those with at most one branch. Whenever existence holds, Lemma~\ref{lem:ob} gives contractibility of the fibre. Once existence has been proved for each word at a given stage, the product of the restriction maps at that stage is a trivial fibration. At limit stages use closure of trivial fibrations under transfinite inverse composition, which follows by lifting successively against boundary inclusions.

Let~$w$ be a remaining word. We may separate its two-generator occurrences. In detail, keep the entire lower skeleton, replace each occurrence by its own generator and project back. Every expression for~$w$ lifts uniquely with this naming. The ordered port diagram identifies its boxes, and every equation lifts, since the typing conditions for rectangular interchange depend only on the one-dimensional paths. Thus two equal expressions with the induced naming remain equal, by lifting a derivation and using rigidity in Lemma~\ref{lem:plane}. This applies to expressions in each slot of each presentation. The projection therefore induces an isomorphism on the categories of presentations over their domain thetas and on the pairs $L_w\inc M_w$. All data on smaller factors pull back. It suffices to extend on the separated word.

Take~$q$ from Lemma~\ref{lem:pad}. Enlarge the free alphabet by the new unary generators, keeping the original ones. Map each new generator to a weak two-unit on the corresponding one-cell in~$A$ and in~$B$. We can extend the prescribed generator paths to them. In the complete target their images are equivalent to the identities on the given one-cells. These identities are joined over the prescribed one-cell path by degeneracy. Concatenating and lifting over that fixed lower path gives the desired path. This argument also applies after replacing the restricted target by~$Y$, by invariance of the homotopy fibres.

By induction a comparison exists on all smaller words of the enlarged alphabet. These include every proper factor of $qw$. In particular, the image of any proper factor of~$w$ occurs in the corresponding relabelled subpasting, and the images of the individual old generators occur in this way. Thus we have comparison data on $L_{qw}$. Restrict along~$q$. By Remark~\ref{rem:substitution} the obstruction on~$w$ for these substituted maps factors up to homotopy through
\begin{equation*}
 N\D_{\mathrm{p}}(w)\ \longrightarrow\ N\D_{\mathrm{p}}(qw)
                         \ \longrightarrow\ K \,.
\end{equation*}
The first map is nullhomotopic by Lemma~\ref{lem:pad}. Lemma~\ref{lem:ob} gives an extension over~$w$ for the substituted maps.

For each old generator, its substituted image in either category is equivalent to its old value. Indeed the padding on either side, when present, is a horizontal product of vertical strings of weak units. A string represents a weak unit by idempotence, and the horizontal product represents one because hom composition preserves inner units. Its action is equivalent to the identity.

Apply Lemma~\ref{lem:change} on the family consisting of the separated word, all its iterated proper factors and the generating data. This gives an extension for the old maps with their originally prescribed paths on generators. On the proper factors of the separated word the space of such paths is contractible by induction. Consequently we may require agreement with the particular comparison pulled back from the smaller stages, using the restriction fibration once more. The isomorphism of attaching pairs now gives the extension at~$w$ itself. This completes the induction.
\end{proof}

\section{Strict comparisons of diagrams}\label{sec:diagrams}
The contractibility in Theorem~\ref{th:path} allows us to choose paths naturally over a diagram. In degree four we use these paths to match actual cells by transport of components.

Let~$I$ be a small ordinary category and $A,B:I\to\U_4$ diagrams with natural comparisons to the same diagram~$Y$ on the pure site. We suppose~$Y$ injectively fibrant as a diagram of simplicial presheaves. In particular each value is injectively fibrant. We assume that, up to coherent equivalence, the arrows of~$Y$ are restrictions of functors of complete targets.

\begin{lemma}\label{lem:natural}
In the setting of Theorem~\ref{th:path}, let the free sources form an~$I$-diagram with generator-preserving transition maps and let the two projections to~$A$ and~$B$ be natural. A natural path on the generating globes over a natural lower-dimensional path extends to a natural path on the whole pure nerve. The space of these extensions is contractible.
\end{lemma}
\begin{proof}
The inclusion of the generating data is a monomorphism of diagrams. Hence restriction of the path spaces with fixed endpoints is a Kan fibration and its strict fibre computes the homotopy fibre. Derived maps of diagrams are ends, computed as limits over twisted arrows~\cite[Proposition~5.1]{GHN}. Since limits commute, the required homotopy fibre is the limit of the corresponding homotopy fibres for $\pureN P_i$ mapping to $Y_j$, one for each $i\to j$. The two endpoints use the maps $P_i\to A_j,B_j$ followed by the comparisons at~$j$. The prescribed path on generators is the restriction of the natural path on the generating data. Theorem~\ref{th:path} makes every fibre contractible. Thus the strict fibre is contractible and has a vertex.
\end{proof}

\begin{lemma}\label{lem:binary}
Let $0\le i<4$ and let $\theta=\G_4\amalg_{\G_i}\G_4$ be the pure theta for one binary product. In the pure representable let~$R$ be the union of the Segal core and all sections of dimension at most three. The inclusion $R\inc y\theta$ is a Segal equivalence.
\end{lemma}
\begin{proof}
Since the core inclusion is a Segal equivalence, it suffices to prove the same for the inclusion of the core into~$R$. If $i=3$ the entire lower skeleton is in the core. Otherwise the only new lower cells in degree $j>i$ are products of two~$j$-faces, one in each globe. A positive map from a pure theta of dimension $i<j\le3$ traverses one or both positions. If it traverses both, its source has one position for the composite or two for the factors. This follows by injectivity in each ordinal, all lengths being one except for the binary ordinal. For each such product in increasing degree $j\le3$ attach the representable of $\G_j\amalg_{\G_i}\G_j$ along its proper part. The proper part includes the two factor globes and the boundary composites already attached. The intersection is exactly that part because a crossing product determines both faces. The pure form of Lemma~\ref{lem:proper} applies.
\end{proof}

\begin{proposition}\label{prop:span}
There is a span of strict natural transformations
\begin{equation*}
                 A\ \xleftarrow{\ \sim\ }\ P\
                    \xrightarrow{\ \sim\ }\ B
\end{equation*}
in~$\U_4$ whose two legs are objectwise Dwyer--Kan equivalences.
\end{proposition}
\begin{proof}
At each index take all triples $(x,y,\gamma)$ with~$x$ an object of~$A$, $y$ an object of~$B$ and $\gamma$ a path between their images in $Y(\G_0)$. This gives a diagram with two projections and a comparison path. Proceed inductively through dimensions $d=1,2,3$. For every prescribed parallel boundary of~$P$ take a generator for each triple
\begin{equation*}
                  (u,v,\gamma)\,,
\end{equation*}
where $u,v$ are actual~$d$-cells of $A,B$ over the projected boundaries, and $\gamma$ is a path between their labels over precisely the boundary path already chosen. Taking every such triple makes this assignment natural in the index. Extend the projections freely and the path by Lemma~\ref{lem:natural}. This produces $P_{\le3}$ and a path~$h$ on its entire pure nerve.

For each parallel pair $u,v$ of three-cells in~$P$, let $u_A,v_A$ and $u_B,v_B$ denote their projections. The boundary path given by~$h$ induces the bottom bijection in the square below. The two comparisons give the vertical bijections. Define $P_4(u,v)$ to be the graph of the unique dashed bijection making the square commute.
\begin{equation*}
\begin{tikzcd}[column sep=huge]
 A_4(u_A,v_A)\arrow[d,"\cong"']\arrow[r,dashed]&B_4(u_B,v_B)\arrow[d,"\cong"]\\
 \pi_0Y_4(f_Au_A,f_Av_A)\arrow[r,"h_*"']&\pi_0Y_4(f_Bu_B,f_Bv_B).
\end{tikzcd}
\end{equation*}
Transport on components is natural because it is induced by lifting the prescribed path in a Kan fibration. We retain the boundary $(u,v)$ as part of each four-cell.

The pairs are closed under every binary product. Indeed for two composable pairs choose paths representing their correspondence on the two top globes. They agree with~$h$ on the entire boundaries, and so give a path on the core of $\theta$ in Lemma~\ref{lem:binary}. On its lower sections the chosen path~$h$ supplies the rest of the data on~$R$. These sections have labels in $P_{\le3}$ by the prescribed lower products. The endpoints on the whole theta are supplied by the two strict diagrams and their labellings. Lemma~\ref{lem:binary} and the simplicial lifting axiom extend the path over the theta. Its restriction to the composite globe proves exactly the desired correspondence. Thus the operations inherited from~$A$ and~$B$ satisfy the strict laws and their lower faces have the required values.

Each projection hits every object up to equivalence. In positive degree below four fix a boundary of~$P$ and a cell of~$A$ over its projection. Lift its label along the boundary path and choose a cell of~$B$ over the other projection whose label is in the resulting component. The comparison for~$B$ permits this choice. Path lifting with that endpoint is possible since the endpoints agree up to a path in the fibre. Thus a triple projects to the specified cell. Reversing the roles of~$A$ and~$B$ gives the other projection. In degree four both projections are bijections on each prescribed fibre.

Composing either projection with its labelling gives the coverage in Lemma~\ref{lem:recognition}. Consequently~$P$ has weak units, both projections preserve them and are Dwyer--Kan equivalences. The transition maps of~$P$ preserve units since they do so after projection to~$A$, which reflects the unit condition by full faithfulness. This proves the assertion in the claimed category.
\end{proof}

\section{Localization}\label{sec:last}
We first construct a functorial representative for every complete target. We then use Proposition~\ref{prop:span} on finite diagrams to compare the levels of the two Rezk nerves.

Use two universes, with small categories and spaces in the first and their categories of models in the second. Write $\mathcal X$ for the ordinary relative category of injectively fibrant complete~$\Th$-spaces with $0$-truncated top fibres, with the objectwise weak equivalences. This relative category presents~$\W_4$ by~\cite[Proposition~11.20]{Rezk}. Indeed, in the model localized at top truncation all objects are cofibrant, and weak equivalences between its fibrant objects are objectwise weak equivalences.

\begin{lemma}\label{lem:section}
There is a relative functor $Q:\mathcal X\to\U_4$ and a natural zigzag of weak equivalences between $\Real Q$ and the identity.
\end{lemma}
\begin{proof}
Choose a functorial fibrant replacement $X\to RX$ with specified fillers for the set of trivial cofibrations in Remark~\ref{rem:functorial}, preserved by the induced maps. For this purpose, add these maps to a generating set of trivial cofibrations and use the following small object argument. At each successor stage attach a copy of the target for every map of a domain into the previous stage which did not factor through any earlier stage. At a limit take the union. Use a regular length exceeding the presentability ranks of the domains. For a lifting problem in the union use its first stage of appearance. Under a map of inputs, send each newly attached copy to the copy chosen at the first stage where its image problem appeared, followed by inclusion into the current stage. This rule is compatible with composition, since stage inclusions are monic and an earlier occurrence still has the same image. Each attachment is a trivial cofibration in the complete model. On fibrant input the replacement map is therefore an objectwise equivalence.

Perform the construction of Theorem~\ref{th:rep} on $RX$, using the specified extensions in increasing weight. We take all generating labels at each step. By Remark~\ref{rem:functorial} the free categories, selected cells and labellings are then functorial. Lemma~\ref{lem:H} is natural in them. Let $QX$ be the resulting selected category. Restrict the nerve comparison to $\Theta_4^+$ and pull back along the selected nerve. This gives a natural span
\begin{equation*}
 \pN QX\ \xleftarrow{\ \sim\ }\ Z_X\
                       \longrightarrow i^*RX \,,
\end{equation*}
where~$i$ now denotes the positive inclusion. The left arrow is an objectwise trivial fibration. Indeed the source of the map to its discrete components in Lemma~\ref{lem:H} is objectwise Kan and $0$-truncated. Naturality of the comparison in Theorem~\ref{th:rep} shows that~$Q$ preserves weak units under maps, and carries equivalences to Dwyer--Kan equivalences. Mark on $Z_X$ all globe vertices over weak units. Their images in $RX$ are equivalences.

There is a natural zigzag
\begin{equation*}
 \Real QX\ \longleftarrow\ \Lambda i_! Z_X\
       \longrightarrow\ \Lambda RX\ \longleftarrow\ RX\
       \longleftarrow\ X \,.
\end{equation*}
Here on $RX$ we mark all equivalence vertices. The first map is an equivalence by Lemma~\ref{lem:markedKan} and the mapping characterization of the marking construction. Requiring the same component to be sent to equivalences more than once gives the same subspace of maps. The map $\Lambda RX\leftarrow RX$ is an equivalence because every functor preserves equivalences. The second map represents the comparison of Theorem~\ref{th:rep} under Proposition~\ref{prop:realize}, so it too is an equivalence. All the intermediate complete objects therefore have the required truncation.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:pres}]
For any small diagram $A:I\to\U_4$, put $B=Q\Real A$. There are strict comparisons of both diagrams into a common~$Y$ as used in Section~\ref{sec:diagrams}. For~$A$ use the natural label of Proposition~\ref{prop:realize} followed by replacement. For~$B$ use the span in Lemma~\ref{lem:section}. Both have target the pure restriction of $R\Real A$. Take an injectively fibrant replacement of this target diagram. The span gives a map in the homotopy category of diagrams, represented by an actual map into this fibrant replacement since the source is cofibrant. It is still a comparison at each index. Proposition~\ref{prop:span} gives a natural span of objectwise weak equivalences between~$A$ and $Q\Real A$. The span need only be natural in~$I$ for each fixed diagram~$A$.

For a relative category $\mathcal C$ write $w\mathcal C^{[k]}$ for the category of~$k$-strings and objectwise weak equivalences between them. We claim that
\begin{equation*}
       Nw\U_4^{[k]}\ \xrightarrow{\ \Real\ }\ Nw\mathcal X^{[k]}
\end{equation*}
is a weak homotopy equivalence for each~$k$. By Lemma~\ref{lem:section} the composite $\Real Q$ is homotopic to the identity on the right. On the left, let $NJ\to Nw\U_4^{[k]}$ be any map from the nerve of a finite poset. By full faithfulness of the ordinary nerve, it is given by a functor $J\to w\U_4^{[k]}$. Apply the span just constructed to $I=J\times[k]$. The arrows in the~$J$ direction of its middle diagram are weak equivalences by two out of three, so the span gives a homotopy between the original map and its composite with $Q\Real$.

These tests imply injectivity on components and on homotopy groups. Indeed any sphere map is represented up to free homotopy by a map out of such a nerve. Use $\mathrm{Ex}^{\infty}$ and a finite subdivision of a triangulated sphere, whose barycentric subdivision is the nerve of a finite poset. A freely nullhomotopic based sphere is based nullhomotopic. For injectivity on components use the same assertion on individual points. Surjectivity on components follows from the homotopy $\Real Q\simeq\id$.

For a vertex~$a$ on the left choose a path from~$a$ to $Q\Real a$ supplied by the span. Applying~$Q$ and changing base point along this path gives a map of homotopy groups from the right at $\Real a$ to the left at~$a$. Postcomposing this map with $\Real_*$ gives an automorphism. Indeed $\Real Q$ is homotopic to the identity, and the two changes of base point differ by the action of a loop. This proves surjectivity in every positive degree.

The displayed maps form the map of Rezk nerves. The complete Segal space generated by a relative Rezk nerve presents its localization~\cite[Theorem~3.8]{MG}. The levelwise equivalences prove the result.
\end{proof}

\section{An intrinsic test for weak units}\label{sec:intrinsic}
The translations in Definition~\ref{def:q} can be tested using only sets of cells, strict functors and lower-dimensional equivalences. The point requiring attention is the action of an object~$e$ of a hom category on arrows of higher degree. A strict functor from the terminal category selecting~$e$ would also have to select strictly idempotent cells over it.

For $0\le m\le3$ define $J_m$ as follows. Take $J_0=*$, a singleton. For $m>0$ there is one object. In degrees $1\le d<m$ take a free nonunital extension with one generator for every parallel pair of $(d-1)$-cells. In degree~$m$ take exactly one cell for every parallel pair and use the forced products. The lower strict laws ensure that the two sides of each law at the top have the same boundary. The unique labelling to a point satisfies Lemma~\ref{lem:recognition}. Thus $J_m\to *$ is a Dwyer--Kan equivalence, and every endomorphism in positive degree is a weak unit at its own level.

\begin{lemma}\label{lem:point}
For every~$H$ of Definition~\ref{def:q} in dimension $m\le3$ and every object~$e$ of~$H$, there exists a strict weak-unit-preserving map $t:J_m\to H$ selecting~$e$.
\end{lemma}
\begin{proof}
The assertion for $m=0$ is immediate. Use the comparison from~$H$ to its complete realization in dimension~$m$, with an injectively fibrant replacement of the pure restriction. We construct~$t$ through degree $m-1$ together with a path from the composite labelling to the constant labelling by identities at~$e$. Start with the constant path on the object. Suppose~$t$ and a comparison path have been constructed below degree $d<m$. For each generator take an actual cell of~$H$ over the specified boundary whose label transports to the component of the iterated identity. Such a cell and a path exist by the comparison on the homs. The path extends across all degree~$d$ products by the proof of Lemma~\ref{lem:ob}. In degree one the subdivision nerve is contractible, and in degree two the lift space~$K$ is a $0$-type since $m\le3$. Only connectedness from Lemma~\ref{lem:connected} is needed in this last case. This calculation uses two given labellings, with no fullness requirement on the constant one.

In degree~$m$ choose, over each boundary, the unique cell of~$H$ corresponding to the iterated identity under transport of components. These assignments preserve every binary product by the proof of Lemma~\ref{lem:binary} and Proposition~\ref{prop:span}, with~$m$ in place of four. Indeed only the two globe paths and the lower homotopy are used in the binary extension. Finally, if the two faces of a cell in $J_m$ coincide, the lower path on both is the same. Transport along this diagonal takes the component of an identity to the component of an identity, by degeneracy in the complete target. Hence its image under~$t$ is a weak unit. This proves the lemma.
\end{proof}

\begin{proposition}\label{prop:internal}
Suppose the homs and their composition functors satisfy the inner hypotheses of Definition~\ref{def:q} in dimension $n=m+1\le4$. Put $H=A(x,x)$. An object~$e$ of~$H$ is a weak unit at~$x$ precisely when $e\m_0 e$ is equivalent to~$e$ in~$H$ and for some strict weak-unit-preserving $t:J_m\to H$ selecting~$e$ all the strict functors
\begin{equation*}
\begin{aligned}
 J_m\times A(x,y)&\xrightarrow{t\times\id}H\times A(x,y)
                           \xrightarrow{\ \m_0\ } A(x,y),\\
 A(y,x)\times J_m&\xrightarrow{\id\times t} A(y,x)\times H
                           \xrightarrow{\ \m_0\ } A(y,x)
\end{aligned}
\end{equation*}
are Dwyer--Kan equivalences. One can equivalently require this for every such~$t$.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:point} a selector exists. The projections off $J_m$ are Dwyer--Kan equivalences. Realization preserves products and identifies the selector~$t$, up to equivalence, with the point~$e$ of the realized hom. Thus, after inverting the projections, the two composites represent precisely left and right translation. The equivalence criterion of Proposition~\ref{prop:realize} proves the assertion.
\end{proof}

For instance, if~$e$ is a weak unit, both legs of the span representing left translation are strict functors and Dwyer--Kan equivalences.
\begin{equation*}
\begin{tikzcd}[column sep=huge]
 A(x,y)&J_m\times A(x,y)\arrow[l,"\pr_2"']\arrow[r,"{\m_0(t,\id)}"]& A(x,y).
\end{tikzcd}
\end{equation*}
To use this test recursively, take equivalence of objects in each lower hom to mean isomorphism in its ordinary truncation, whose morphisms are equivalence classes of objects in the next hom. In degree zero use equality. The composition and identity classes in the truncation are well defined by the inner hypotheses and the translation criterion, as also follows from the hom formula of Proposition~\ref{prop:realize}. These truncations give the same equivalences of objects as realization by induction. Thus the test terminates in sets and bijections. No selector is part of the structure or is required to be preserved by a morphism.

\section{The Tamsamani model}\label{sec:tam}
To relate Theorem~\ref{th:pres} to the formulation in~\cite[Section~7]{Sim}, we compare the target with the Tamsamani model. Let $\T_n$ be the recursive Tamsamani category of~\cite[Sections~1.2--1.4, with the correction in footnote~1]{Toen}. Thus $\T_0$ consists of sets. An object of $\T_n$ is a simplicial object in $\T_{n-1}$ with discrete degree zero and Segal maps which are $(n-1)$-equivalences. Morphisms are natural transformations. A morphism is an equivalence if it induces an $(n-1)$-equivalence on each hom and is essentially surjective on the ordinary category obtained by replacing each hom by its set of equivalence classes of objects. This category is defined by the Segal maps since taking equivalence classes preserves products and disjoint unions. Use bijections in degree zero. We regard these objects as multisimplicial sets and write $j_n$ for their inclusion as discrete multisimplicial spaces.

\begin{proposition}\label{prop:tam}
The localization of $\T_n$ at the indicated equivalences is equivalent to the full subcategory of complete~$n$-fold Segal spaces with $0$-truncated top hom spaces.
\end{proposition}
\begin{proof}
Use the injective model for multisimplicial spaces, with functorial completion $R_n$ into fibrant complete~$n$-fold Segal spaces. Work with the relative category of these fibrant objects having the stated truncation. We prove by induction that $R_n j_n$ takes values there and preserves and reflects equivalences. At $n=0$ use discrete spaces and $\pi_0$ on Kan $0$-types.

For $T\in\T_n$, perform the inner completion in each outer degree. It preserves products and disjoint unions up to equivalence on such objects by induction. More explicitly, over a tuple of objects the inner completion of $T_m$ is equivalent by the Segal map to the product of the completions of its~$m$ homs. The resulting outer simplicial object is therefore a category object in $(\infty,n-1)$-categories with discrete object space. Its completion, in the sense of~\cite[Theorem~7.18]{Rect} and~\cite[Theorem~5.6.2]{GH}, is $R_n j_nT$ up to equivalence. Indeed mapping to a complete target first applies the inner localization in every degree and then the outer completion, by the mapping property in each case. Full faithfulness of this completion identifies the homs at the original objects with the indicated inner completions. All objects are equivalent to original ones. This gives the truncation and the equivalence criterion by induction, as well as preservation of products and disjoint unions since the original object sets and the hom formulas have those properties.

Here is a functorial inverse after localization. For a fibrant complete~$X$ as in the assertion take the set of vertices~$O$ of its object space, evaluated at the inner zero multi-index. For $\mathbf x=(x_0,\ldots,x_m)\in O^{m+1}$ set
\begin{equation*}
 E_m(X,\mathbf x)=X_m\times_{X_0^{m+1}}\{\mathbf x\}
\end{equation*}
in the inner presheaves, using the constant sections given by degeneracies. The map to $X_0^{m+1}$ is an inner injective fibration. Indeed the external pushout product of the outer vertex inclusion with any inner objectwise trivial monomorphism is an objectwise trivial monomorphism. Thus this is a homotopy fibre. The fibres are fibrant complete objects in the inner directions, since local objects are closed under homotopy limits. The Segal maps identify them up to equivalence with products of the homs. Thus each has $0$-truncated top hom spaces in its inner dimension, even when $X_0$ itself has higher homotopy.

Construct $D_nX$ and an intermediate multisimplicial space $H_nX$ by
\begin{equation*}
 (D_nX)_m=\coprod_{\mathbf x}D_{n-1}E_m(X,\mathbf x),
 \qquad
 (H_nX)_m=\coprod_{\mathbf x}H_{n-1}E_m(X,\mathbf x)\,.
\end{equation*}
Start with $D_0=\pi_0$ and $H_0=\id$. The operators on tuples and fibres are strict. The formulas give canonical, natural product isomorphisms for both constructions, including the empty product. At degree zero the fibres are points. Inductively $D_{n-1}$ carries equivalences to equivalences, so the Segal maps show $D_nX\in\T_n$.

Induction gives natural maps
\begin{equation*}
               j_nD_nX\ \longleftarrow\ H_nX\ \longrightarrow\ X \,.
\end{equation*}
The left map is an objectwise equivalence. For the right map, the inner induction after inner completion gives the simplicial object with levels $\coprod_{\mathbf x}E_m(X,\mathbf x)$ up to equivalence. Its map to~$X$ restricts to the hom equivalences at the chosen vertices and hits every object. It therefore becomes an equivalence after completion. This proves, using reflection for $R_n j_n$, that $D_n$ takes equivalences to equivalences. Applying $R_n$ to the span and using $X\to R_nX$ gives the comparison on the complete side.

On the discrete side every map $f:j_nT\to X$ factors naturally through $H_nX$. To see this, a map from a Tamsamani object to a discrete set splits its domain as the disjoint union of the fibres. This follows degreewise by induction, since the structure maps respect the decomposition and the Segal equivalences restrict to the summands~\cite[Section~1.3, footnote~1]{Toen}. For a tuple $\mathbf x$ in $T_0$, its image consists of actual vertices. Since $T_0$ is constant in the inner directions, the restriction to that summand is a map
\begin{equation*}
 j_{n-1}\bigl(T_m(\mathbf x)\bigr)\longrightarrow E_m(X,f\mathbf x)\,.
\end{equation*}
The inner induction factors it through $H_{n-1}E_m(X,f\mathbf x)$. Naturality assembles these factorizations over all tuples and operators, with $H_0=\id$ at the last step.

Apply the factorization to the completion map $j_n T\to R_n j_nT$. Composing with the left leg of the span gives a morphism $T\to D_nR_nj_nT$. Its completion is an equivalence by two out of three, so reflection gives an equivalence in $\T_n$. The two natural comparisons prove the proposition.
\end{proof}

\begin{corollary}\label{cor:sim}
With weak units interpreted as in Definition~\ref{def:q}, the two relative categories~$\U_4$ and $\T_4$ have equivalent $\infty$-categorical localizations. In particular their ordinary localizations are equivalent.
\end{corollary}
\begin{proof}
Combine Theorem~\ref{th:pres} with Proposition~\ref{prop:tam}. The change from complete theta spaces to complete iterated Segal spaces preserves the top hom fibres, since the rectangular comparison restricts on globes and their boundaries to the corresponding iterated hom diagrams~\cite[Corollaries~7.2 and~7.3]{BR}. Taking homotopy categories gives the last assertion.
\end{proof}

Theorem~\ref{th:paste} supplies the initial labelling through dimension three. Lemma~\ref{lem:H} uses $0$-truncation over a fixed three-dimensional boundary to recover a set of four-cells. In Lemma~\ref{lem:ob} the space of comparison paths is a $0$-type over a three-cell and a $1$-type over a two-cell. Hence it suffices in degree two to kill the induced map on fundamental groups. Lemma~\ref{lem:pad} gives this vanishing after substitution, and Lemma~\ref{lem:change} transfers the extension back to the original labellings.

\begingroup
\renewcommand*{\bibfont}{\normalfont\small}
\setlength{\bibitemsep}{2pt}
\raggedright
\printbibliography
\endgroup
\end{document}